\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{theorem}[thm]{Theorem}
\newtheorem{proposition}[thm]{Proposition}
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{corollary}[thm]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}

\tikzset{base/.style={rectangle,draw=black!75,align=center,inner sep=3pt,font=\small,text width=39mm,minimum height=11mm},
inside/.style={base,thin},outside/.style={base,dashed,draw=citeblue},result/.style={base,thick,fill=black!8},assume/.style={base,draw=linkred,double,double distance=.8pt,line width=.7pt},arr/.style={-{Stealth[length=2mm]},semithick}}

\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\mathscr}{\mathcal}
\newcommand{\Qp}{\mathbb Q_p}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\OO}{\mathcal O}\newcommand{\cA}{\mathcal A}\newcommand{\cT}{\mathcal T}
\newcommand{\D}{\mathcal D}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Three-term supercongruences and the Frobenius order of a rigid Calabi--Yau threefold},pdfauthor={Santiago Pineda Montoya and Vedran Menđušić}}
\title[Three-term supercongruences]{Three-term supercongruences and the Frobenius order of a rigid Calabi--Yau threefold}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Santiago Pineda Montoya, Independent Researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Vedran Men{\dj}u\v{s}i\'c, Independent Researcher, Croatia}
\date{}
\makeatletter
\let\OriginalAuthors\@setauthors
\def\@setauthors{\OriginalAuthors\par\nobreak\smallskip
  \centerline{\normalfont\small\itshape Research Manuscript}}
\makeatother
\begin{document}

\begin{abstract}
We prove a three-term congruence modulo $p^{4s-1}$ for seven truncated periods, with no ordinarity assumption. A Hecke operator of weight $-2$ gives $3s$ digits. A trace estimate and interpolation on a rational cover give the other $s-1$. For two periods of level eight, a dihedral projection increases the determinant exponent to $3s+2$. We realize the corresponding congruence module inside the completed Frobenius order of the middle numerical motive of a rigid Calabi--Yau threefold at good primes. Its exceptional digit has an intersection criterion. Two fixed self-correspondences in characteristic zero cannot account for the independent columns. Among all primes $5\le p<13000$ precisely six gain an extra digit from height two on. A formula for $p\ge11$ uses residues and truncations of length at most $p$.
\end{abstract}
\maketitle
\section{The congruences}
A holomorphic period and a second solution of its inhomogeneous equation can give the same modular form in two different ways. The period supplies finite sums, while division of the second solution by the first can give a primitive of a Hecke eigenform. Does the finite sum retain both roots of the Hecke polynomial, even when there is no unit root? We answer this for seven explicit sums. Theorem~\ref{extra} compares two of them. Their determinant is divisible by two more powers of $p$ than the shared recurrence alone predicts. The mechanism is a quadratic polynomial relation among three local residues, transported through the trace. Theorem~\ref{contact} describes the resulting congruence module. Theorem~\ref{numreal} and Corollary~\ref{intersection} place the two columns in the endomorphism algebra of the degree-three numerical motive over a finite field. Proposition~\ref{walk} gives the corresponding return laws in dimension four.

Use $v_p(p)=1$, $v_p(0)=+\infty$, and $\Zp$ for the ring of $p$-adic integers. Write $q=e^{2\pi i\tau}$ and $\eta_j=\eta(j\tau)$ for the Dedekind eta function on the upper half-plane. Let $a_p(L)$ denote the coefficient at $q^p$ of the indicated normalized form
\[
 f_6=(\eta_1\eta_2\eta_3\eta_6)^2,\qquad
 f_8=(\eta_2\eta_4)^4,\qquad f_9=\eta_3^8.
\]
Each spans $S_4(\Gamma_0(L))$ at its level. Indeed, these groups have genus zero, four cusps and no elliptic points, and the eta-products vanish simply at all cusps. For a sequence $u=(u_n)_{n\ge0}$ and a positive integer $m$ put
\[
 H_s(m)=\sum_{0\le n<mp^s}u_n\quad(s\ge0),\qquad H_{-1}(m)=0 .
\]
\begin{theorem}\label{main}
For every prime $p\ge5$, $m\ge1$ and $s\ge1$ one has
\begin{equation}\label{eqmain}
 H_s(m)-a_p(L)H_{s-1}(m)+p^3 H_{s-2}(m)\in p^{4s-1}\Zp
\end{equation}
in each of the following cases.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=9mm]
\item $L=8$ and $u_n=256^{-n}\binom{2n}{n}^{4}$.
\item $L=6$ and $u_n=64^{-n}D_n\binom{2n}n$, where
\[
 D_n=\sum_{j=0}^n\binom nj^2\binom{2j}j\binom{2n-2j}{n-j}.
\]
\item $u_n=c^{-n} A_n B_n$ for any row of Table~\ref{par}. Here $A_0=1$, $A_1=b$,
\begin{align}
 (n+1)^3A_{n+1}&=(2n+1)(an(n+1)+b)A_n-cn^3A_{n-1},\label{Arec}\\
 \sum_{n\ge0} B_n w^n&=(1-2aw+cw^2)^{-1/2}.\label{Brec}
\end{align}
\end{enumerate}
\end{theorem}
\begin{table}[ht]
\centering
\caption{Parameters of the five Legendre products. Signs refer to the coordinate $t=q+O(q^2)$.}\label{par}
\begin{tabular}{lrrrrr}
\toprule
Series & $a$ & $b$ & $c$ & $L$ & Involution\\
\midrule
$\alpha$ (signed Domb)&$-10$&$-4$&64&6&$W_3$\\
$\gamma$ (Ap\'ery)&17&5&1&6&$W_6$\\
$\delta$ (Almkvist--Zudilin)&$-7$&$-3$&81&6&$W_2$\\
$\epsilon$&12&4&16&8&$W_8$\\
$\zeta$&9&3&$-27$&9&$W_9$\\
\bottomrule
\end{tabular}
\end{table}

For the Ap\'ery row the second factor is the Legendre polynomial $P_n(17)$, giving $1,85,31609$ as the first three products. In the other rows $c^{-n}$ is fixed by an expansion at a modular cusp.

The period in (i) is $\,{}_4F_3(\frac12,\frac12,\frac12,\frac12;1,1,1;z)$ at $z=1$. For $m=s=1$ this is Kilbourn's congruence \cite{ki}, one of the fourteen cases treated by Long, Tu, Yui and Zudilin \cite{ltyz}. For Dwork quotients see \cite{zu}, and for deformations at the first cut see \cite{chen}. The general setting includes constant-term congruences \cite{mv}, Cartier and Frobenius methods \cite{bv}, modular parametrizations \cite{be} and the Hecke action on weakly holomorphic forms \cite{aa}. We address a three-term error at arbitrary height. The five Legendre products are specified by their series. We do not assign them all to rigid Calabi--Yau threefolds.
\begin{corollary}\label{unit}
If $a_p(L)$ and $H_0(m)$ are units, then all cuts are units and $H_s/H_{s-1}$ agrees modulo $p^{3s}$ with the unit root $\alpha$ of $X^2-a_p(L)X+p^3$.
\end{corollary}
\begin{proof}
Reduce modulo $p$ for the first assertion. The errors $e_s=H_s-\alpha H_{s-1}$ satisfy $e_s=(p^3/\alpha)e_{s-1}+O(p^{4s-1})$ with $e_0=H_0$.
\end{proof}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[node distance=7mm and 9mm]
\node[outside] (a) {Modular coordinates and cusp divisors};
\node[inside,right=of a] (b) {Hecke action in weight $-2$};
\node[result,right=of b] (c) {Integral truncated error $Q_s$};
\node[inside,below=of a] (d) {Degree $p$ trace and pole bounds};
\node[inside,below=of b] (e) {Interpolation and interior residues};
\node[result,below=of c] (f) {Two cusp residues and $4s-1$};
\draw[arr] (a)--(b);\draw[arr] (b)--(c);\draw[arr] (a)--(d);
\draw[arr] (d)--(e);\draw[arr] (e)--(f);\draw[arr] (c)--(f);
\end{tikzpicture}
\caption{The Hecke action gives $3s$ digits. The trace and interpolation supply the remaining $s-1$.}
\end{figure}
\section{Modular data and two coordinates}
The base coordinate $q$ determines the truncations. A second parameter $u$ on a possibly larger modular curve makes the square roots rational. Write $\partial=q\,d/dq$ and $\delta=u\,d/du$. In all cases $q=\pm u^e$, $\delta=e\partial$, and $\Theta=G(t)=\sum A_nt^n$ with $t=q+O(q^2)$ and $\Theta(0)=1$. Put
\[
 d=\frac{\partial t}{t\Theta},\qquad M=\Theta^2d,\qquad
 \sum_{n\ge0}\lambda_n t^{-n}=S^{-1},\qquad b_*=\frac M S .
\]
The expansion fixes the sign at one pole of $t$ and $u_n=A_n\lambda_n$. Use $X$ for a coordinate on the second curve and $h=\delta X/\Theta$.
\subsection{The five quadratic cases}
On $X_0(L)$ take $e=1$, $u=q$. The eta exponents of $t,\Theta$, ordered by increasing divisors of $L$, and the denominators of the two zero cusps of $t$ are as follows.
\begin{center}
\begin{tabular}{lrrc}
\toprule
 & $t$ & $\Theta$ & zeros of $t$\\
\midrule
$\alpha$ & $(-6,6,-6,6)$ & $(4,-2,4,-2)$ & $6,2$\\
$\gamma$ & $(12,-12,-12,12)$ & $(-5,7,7,-5)$ & $6,1$\\
$\delta$ & $(-4,-4,4,4)$ & $(3,3,-1,-1)$ & $6,3$\\
$\epsilon$ & $(8,-8,-8,8)$ & $(-4,6,6,-4)$ & $8,1$\\
$\zeta$ & $(6,-12,6)$ & $(-3,10,-3)$ & $9,1$\\
\bottomrule
\end{tabular}
\end{center}

The modular parametrizations and operators are given in \cite[\S9]{be}, with signs adjusted to \eqref{Arec}. In particular the involutions in Table~\ref{par} fix $t$. The zeros are simple, the other two cusps are simple poles, and $\Theta$ has simple zeros precisely at those poles. These statements follow from the cusp order formula for $\prod_{j\mid l}\eta_j^{r_j}$ at denominator $v$,
\[
 \frac{l}{24\gcd(l,v^2)}\sum_{j\mid l}r_j\frac{\gcd(v,j)^2}{j}.
\]
Further,
\begin{equation}\label{quadratic}
 t\Theta^2=f_L,\qquad d^2=\Delta(t)=1-2at+ct^2,\qquad S=d/(\sqrt c\,t),\qquad b_*=\sqrt c\,f_L .
\end{equation}
For the second equality compare $(\partial t/t)^2$ and $\Theta^2\Delta$ in weight four through degree four, the Sturm bound. Both are holomorphic by the divisors above. Since $d$ is the nontrivial square root on the degree two cover, the involution negates $d$ and hence $\Theta$ in weight two. The substitution $X=(1-d)/t$ gives
\begin{equation}\label{Xquadratic}
 t=\frac{2(X-a)}{X^2-c},\qquad h=X-a,\qquad X=a+\tfrac12(a^2-c)q+\cdots .
\end{equation}
Indeed $d=1-Xt$ and differentiation gives $h$. Thus $X$ generates the full function field. Its four cusp values $a,\infty,\sqrt c,-\sqrt c$ remain distinct for $p\ge5$, since $c(a^2-c)$ is supported on $2,3$.

\subsection{The central-binomial transform of Domb}
On the base take the row $\alpha$, so $A_n=(-1)^nD_n$ \cite{shv}. Here $\lambda_n=(-1)^n\binom{2n}n/64^n$. On the cover $q=u^2$ of level twelve, eta indices now refer to $u$. One has
\begin{align}
 X&=\eta_1^{-3}\eta_2^2\eta_3\eta_4^{-1}\eta_6^{-2}\eta_{12}^3=u+3u^2+\cdots,\qquad
 h=X(1+3X),\notag\\
 t&=\frac{h^2}{(1+2X)(1+4X)(1+6X)},\qquad
 S=\frac{1+6X+12X^2}{4h},\qquad S^2=1+\frac1{16t}.\label{XD}
\end{align}
Here and below the eta criterion gives trivial character. For denominators $1,2,3,4,6,12$ the orders of $X,t,\Theta$ are respectively
\[
 (-1,0,0,0,0,1),\quad(-1,-1,-1,2,-1,2),\quad(1,1,1,0,1,0).
\]
The simple pole gives a coordinate. The function $h$ has degree at most two with its only pole at infinity, and its two zeros are the zeros of $t$. Hence $h^2/t$ is a cubic polynomial. Expansion at $u=0$ gives \eqref{XD}. The six cusp values are $0,-1/3,-1/2,-1/4,-1/6,\infty$. Finally
\begin{equation}\label{old}
 b_*=4\big(f_6(u)+2f_6(u^2)\big).
\end{equation}
Square both sides and use $b_*^2=16\Theta^4t(1+4t)$. Both squares are holomorphic at every cusp. The eta products agree through degree 16, the weight eight Sturm bound at level twelve, and the leading terms fix the sign.

\subsection{Four equal parameters}
On $X_0(4)$ take $l=\lambda(2\tau)$, where $\lambda$ is the classical modular lambda function, and
\[
 t=l(1-l)/16,\qquad \Theta=\vartheta_3(2\tau)^4,\qquad d=1-2l .
\]
Indeed $\partial l=l(1-l)\Theta$ and the quadratic transformation and Clausen identity give $G(t)=\sum_{n\ge0}\binom{2n}n^3t^n$ \cite[\S9]{be}. The coordinate $l$ takes values $0,1,\infty$ at the three cusps and $W_4$ sends $l$ to $1-l$. Thus $t$ has a double pole, $\Theta$ a simple zero there and $W_4$ negates $\Theta$ in weight two.

The choice $q=-u^2$ is essential for a rational coordinate with split cusps. On $X_0(8)$, with $u=e^{2\pi iz}$ and eta indices referring to $u$, put
\[
 X=\frac{\eta_2^4\eta_8^8}{\eta_4^{12}},\qquad
 \Theta=\frac{\eta_2^8}{\eta_4^4},\qquad h=X .
\]
Since $2\tau=4z+1$, $\lambda(4z)=16X^2$ and $l=16X^2/(16X^2-1)$ by the theta transformations. Consequently
\begin{equation}\label{XH}
 t=\frac{-X^2}{(1-16X^2)^2},\quad d=\frac{1+16X^2}{1-16X^2},\quad
 S=\frac{1+16X^2}{8X},\quad S^2=1-\frac{1}{64t}.
\end{equation}
The derivative of $l$ gives $h$. The cusp order formula gives a single simple pole of $X$ at denominator four and $X=u+O(u^2)$. The cusps are $0,\infty,\pm1/4$ in this coordinate. Here $\lambda_n=\binom{2n}n/256^n$ and
\[
 b_*=\frac{8X\Theta^2}{1-16X^2}=8 f_8(u),
\]
by $1-16X^2=\vartheta_4(4z)^4/\vartheta_3(4z)^4$.
In all three models $B=b_*/\Theta^2=d/S$ is regular away from the cusps, integrally at $p\ge5$. For \eqref{XD} this follows also by squaring $B$. The poles of $X$ are single rational cusps. The only nonrational cusps in our tables are the two of denominator three at level nine.

\section{A Hecke identity at a pole}
Let $C(\sum a_jq^j)=\sum a_{pj}q^j$ and $Vv=v(q^p)$. Both operations commute with the indicated changes from $q$ to $u$, since $p$ is odd. In weight $-2$ we use $\cT=V+p^3C=p^3T_p^{(-2)}$. Write
\[
 P_s=G_{<mp^s}(t)/\Theta,\quad P_{-1}=0,\qquad
 W_s=P_s-\cT P_{s-1}+p^3P_{s-2}\quad(s\ge1).
\]
The notation $<n$ retains powers $0,\ldots,n-1$. For a polynomial $J$ let $\ell(J)=\sum_j\lambda_j[t^j]J$.
\begin{lemma}\label{adj}
For $N=mp^s$, $W_s=J_s(t)/\Theta$ with $\deg J_s<N$. Moreover
\[
 \ell(J_s)=H_s-a_p(L)H_{s-1}+p^3H_{s-2}.
\]
\end{lemma}
\begin{proof}
First work at the base level. The Hecke correspondence preserves cusp denominators and commutes with the indicated involution, since one may quotient by subgroups of coprime orders in either order. A cusp pole grows by a factor at most $p$. If $t$ has pole order $j=1$ or $2$, then $P_{s-1}$ has pole order at most $j(N/p-1)+1$. Multiplying its Hecke image by $\Theta$ leaves order at most $jN-p(j-1)-1\le j(N-1)$. The product is invariant under the involution. Its only possible poles lie above infinity on the $t$-line, proving polynomiality and the degree bound.

Now work on the cover. The $u$-expansion identifies the same operator there, and $T_p^{(4)}b_*=(C+p^3V)b_*=a_p(L)b_*$, by \eqref{quadratic}, \eqref{old} and the level eight formula. At a pole $x$ of $t$ write $\rho_x(P)=\Res_x P b_*\,du/u$, where $du/u$ denotes $2\pi i\,dz$ in the uniformizing variable. Then
\[
 \rho_x(J/\Theta)=\Res_x \frac{J(t)}{e S}\frac{dt}{t}
 =-\frac{j_x}{e}\,S(x)\ell(J)
\]
with $j_x$ the pole order on the cover and $S(x)=\pm1$.

We detail the local adjunction. For the slash operator including $\det(g)^{k/2}$, both $\cT$ and $T_p^{(4)}$ are $p$ times the sum of the respective slashes over the $p+1$ cosets. All branches from $x$ land at the same cusp $x'$ and all branches from $x'$ return to $x$. Indeed each denominator has a unique cusp except at level nine, where a cusp of denominator three and numerator $a$ is sent to numerator $pa\bmod3$ by either type of triangular representative, since $p^{-1}=p\bmod3$. Thus
\[
 \Res_x(\cT P)b_*\,du/u=\Res_{x'}P(T_p^{(4)} b_*)\,du/u.
\]
To see this, pull the two factors back along the two maps of the Hecke correspondence, identifying the weight lines by the determinant-normalized isogeny. Their product has weight two and is a differential. Summing the residues over the points above $x$ gives the trace on the first map. The dual isogeny interchanges the two maps, with the scalar matrix acting trivially. The same set of points, after interchange, lies over $x'$. The trace of a differential sums its residues, including at ramification, as follows by substitution of a local power parameter. This proves the equality with the same normalizing factor $p$ on each side.

If $x'\ne x$ then $L=9$ and $p\equiv2\bmod3$, so $a_p(9)=0$ by the eta product. Otherwise the residue factor is identical on both sides. Applying the formula to $P_{s-1}$ proves the assertion.
\end{proof}

\section{An integral error}
For $s\ge1$ set
\[
 L_s=p^{-3s}(P_s-VP_{s-1}),\qquad Q_s=p^{-3s}J_s,\qquad L_0=P_0 .
\]
Here the subscript on $L_s$ denotes height, independently of the level $L$.
\begin{lemma}\label{core}
One has $L_s\in\Zp[[q]]$, $Q_s\in\Zp[t]$ and, for $s\ge1$,
\begin{equation}\label{rec}
 L_s=C L_{s-1}+Q_s/\Theta,\qquad
 Q_s=-[G(t)(C L_{s-1})(q(t))]_{<mp^s}.
\end{equation}
\end{lemma}
\begin{proof}
The first identity uses $CV=1$, including the convention $P_{-1}=0$. Since $P_s$ and $VP_{s-1}$ both start with $1+O(q^{mp^s})$, multiplication by $\Theta$ and truncation give the second identity, by the degree bound. The series $t,\Theta$ are integral with unit leading terms, so induction proves both integrality assertions.
\end{proof}
This gives $3s$ digits, proving the theorem for $s=1$. Assume henceforth $s\ge2$, and set
\[
 r=s-1,\qquad K=mp^r,\qquad N=pK,\qquad
 D_n^*(t)=\sum_{j<n}\lambda_j t^{-j},\qquad R_n=S D_n^*(t).
\]
Changing variables in \eqref{rec}, and using $V$ as the constant-term adjoint of $C$, gives
\begin{equation}\label{ct}
 -\ell(Q_s)=\CT_u(C L_r)b_*R_N
 =\CT_u L_r(V b_*)\big(VR_N-\chi R_K\big),
\end{equation}
where $\chi=(\frac cp)$ in the quadratic cases and $\chi=1$ otherwise. Indeed $M=\Theta\partial t/t$ supplies the Jacobian, and replacing $q$ by $\pm u^e$ leaves the constant term unchanged. The subtracted product has positive order since $L_r=O(u^{eK})$, $V b_*$ vanishes and $R_K$ has pole order at most $eK$. All substitutions fix coefficient scalars, including $\sqrt c$.

\section{A trace on the rational curve}
Let $\OO$ be the integers of the unramified quadratic extension of $\Qp$. Work in the $p$-adic completion $\cA$ of $\OO[X,1/(X^{p^2}-X)]$. At each finite residue point of $\F_{p^2}$ choose a lift $a_0$ and write $z=X-a_0$. Local series are in $\varprojlim_\nu(\OO/p^\nu)((z))$. A pole bound $A+Bn$ at digit $n$ means that modulo $p^{n+1}$ all exponents are at least $-A-Bn$. Digit indices begin at zero. We call a disc interior if its reduction is not a cusp.

\begin{lemma}\label{sigma}
There is a substitution $\sigma:X\mapsto Y$ in $\cA$ with expansion $X(u^p)$ at $u=0$ and $Y\equiv X^p\bmod p$. In a finite disc write $y=Y-a'_0$ with $a'_0\equiv a_0^p\bmod p$. Then
\[
 y=z^p+\sum_{n\ge1}p^n y_n(z),\qquad \ord_z y_n\ge1-2n .
\]
In particular $Y'/p$ has pole bound $2+2n$ at digit $n$.
\end{lemma}
\begin{proof}
The monic product with roots $X(u^p),X(\zeta_p^j u^{1/p})$ for $0\le j<p$ has modular coefficients by the Hecke correspondence. Their only possible pole is the single cusp pole of $X$, fixed as a cusp class. They are polynomials in $X$, integral at $p$ by expansion in $u$ and series inversion at the initial cusp, where the leading coefficient of $X-X(0)$ is a unit. Symmetry removes the roots of unity. Reduction at a prime above $p$ gives
\[
 \Phi(X,Y)\equiv (Y-X^p)(Y^p-X)\pmod p .
\]
Hensel's lemma separates the first root in $\cA$ and identifies its expansion by uniqueness. Substitution is defined since $Y^{p^2}-Y$ reduces to a unit there.

In a disc write the equation as $(y-z^p)(y^p-z)+pD(z,y)=0$ with $D$ integral. Replace $pD$ by $TD$ and solve in powers of the formal variable $T$ about $y=z^p$. The linear coefficient $z^{p^2}-z$ has order one. At step $n$ any product of $j\ge2$ previous correction terms with indices summing to $n$ has order at least $j-2n$, before division by this coefficient. Terms from $TD$ use indices summing to at most $n-1$. The asserted estimate follows by induction and specialization $T=p$. Differentiation gives the last claim.
\end{proof}

Substitution makes $\cA$ finite free of rank $p$ over its image, with basis $1,X,\ldots,X^{p-1}$. This holds modulo $p$ by localization of the usual polynomial basis and lifts by completeness and absence of torsion. The same argument in local Laurent rings uses $1,z,\ldots,z^{p-1}$. The global basis remains a local basis, so trace commutes with expansion. The trace $\Tr$ below is for this degree $p$ map, with the target variable renamed after taking trace.

\begin{lemma}\label{trace}
Integral series have trace in $p$ times the target ring. Moreover
\[
 \Res_y\Tr(F)\,dy=\Res_z F(z)y'(z)\,dz .
\]
\end{lemma}
\begin{proof}
The first assertion follows from pure inseparability modulo $p$. For the second, set $y=z^p+Tc(z)$ with $c=(y(z)-z^p)/p$. Lift the basis first in $T$. At $T=0$ the identity holds on monomials. After inverting $p$ coefficient by coefficient in $T$, differentiation at fixed $y$ gives, for $F$ independent of $T$,
\[
 \frac{d}{dT}\Tr_T(F)=-\Tr_T\!\left(\frac{c F'}{p z^{p-1}+T c'}\right).
\]
Indeed the derivation at fixed $y$ acts on $z$ by $-c/(p z^{p-1}+Tc')$. In a multiplication matrix the change of basis contributes a commutator of trace zero. All series operations here are formal in $T$, and differentiation in $z$ is continuous at finite $p$-adic precision. If the residue identity holds through degree $n-1$ for arbitrary inputs, the derivative of the left side through that degree is $-\Res_z cF'\,dz=\Res_z c'F\,dz$, the derivative of the right side. This proves degree $n$ by induction. Both original series are integral in $T$, so one can put $T=p$.
\end{proof}

\section{A pole bound independent of the cut}
Put $\Lambda=(Y'/p)h(X)/h(Y)$. This is integral in $\cA$ and has expansion $V\Theta/\Theta$ at $u=0$ by the chain rule. At interior discs composition of an integral rational function regular at the image point with $Y$ costs at most $2n$ pole order at digit $n$, by Taylor expansion in the corrections of Lemma~\ref{sigma}.

\begin{lemma}\label{bound}
For $r\ge0$, $Z_r=\Theta L_r$ belongs by expansion to $\cA$ and has pole bound $1+2n$ at digit $n$ in each interior disc. The differential
\[
 \omega_r=L_r(Vb_*)\,du/u
 =Z_r\Lambda^2 B(Y)\,\frac{dX}{h(X)}
\]
has pole bound $5+2n$ there.
\end{lemma}
\begin{proof}
The initial $Z_0$ is a polynomial in $t$. For $Z=\Theta L$ satisfying the bound we have
\[
 \Theta C L=\frac{1}{p}\Tr(\Lambda Z).
\]
This is integral by Lemma~\ref{trace}. At the initial cusp the map is $u\mapsto u^p$, so the normalized trace is $C$ on Laurent monomials, and $C((V\Theta)L)=\Theta C L$. Expansion is injective by reduction of rational functions modulo $p$ and successive lifting.

For $j\ge0$ the coefficient of $y^{-j-1}$ on the right equals
\[
 \Res_z y^j (y'/p)^2\frac{h(X)}{h(Y)}Z\,dz
\]
by Lemma~\ref{trace}. The factors following $y^j$ have combined pole bound $5+2n$. Each factor $y$ starts at degree $p$ or contributes order at least $1-2i$ at cost $i\ge1$, a loss at most $(p+1)i$. Thus a residue at digit $n$ requires $pj\le4+(p+1)n$, implying $j\le2n$ even at $p=5$. This proves stability of the bound. Adding the regular polynomial $Q_{r+1}(t)$ as in \eqref{rec} completes the induction. The estimate for $\omega_r$ follows from its displayed expression and the regularity of $B$.
\end{proof}

\section{Two interpolation identities}
The extra precision uses the fact that the truncation becomes a polynomial or a Laurent polynomial after a change of variable. We use the following observation. If $F$ is an integral Laurent polynomial with $F'$ divisible by $p^r$, and units $x,y$ agree modulo $p$, then $F(x)-F(y)$ is divisible by $p^{r+1}$. In the Taylor term of degree $j\ge1$ the valuation is at least $r+j-v_p(j)$. For ordinary polynomials no unit condition is needed.

\subsection{A single square root}
In cases (i) and (ii) write $R_n=F_n(S)$, with
\[
 F_n(Z)=Z\sum_{j<n}4^{-j}\binom{2j}j(1-Z^2)^j .
\]
Then
\begin{equation}\label{one}
 F_n'(Z)=\frac{2n}{4^n}\binom{2n}n(1-Z^2)^{n-1},\qquad
 F_{pK}(Z)\equiv F_K(Z^p)\pmod{p^{r+1}} .
\end{equation}
The derivative telescopes. Set $w=1-Z^2$ and take $Z=(1-w)^{1/2}$. By the observation above $Z^p$ can be replaced in $F_K$ by $(1-w^p)^{1/2}$. This gives $1+O(w^{pK})$, as does $F_{pK}$. The original difference divided by $Z$ is a polynomial of degree less than $pK$ in $w$. This proves the congruence.

\subsection{A quadratic radical}
In case (iii) put $\kappa=\sqrt{a^2-c}\in\OO^\times$, $Z=(X-a)/\kappa$, and $w=1/(ct)$. By \eqref{Xquadratic},
\[
 w=\frac{2a+\kappa(Z+Z^{-1})}{2c},\qquad
 S=\frac{\kappa(Z^{-1}-Z)}{2\sqrt c},\qquad S^2=\Delta(w).
\]
Thus $R_n=F_n(Z)=S\sum_{j<n} B_jw^j$ is anti-invariant under $Z\mapsto Z^{-1}$, with exponents in $[-n,n]$. Define $\beta=(\frac{a^2-c}p)$ and $\phi(Z)=\beta Z^p$.

\begin{lemma}\label{two}
One has $F_n'\in n\OO[Z,Z^{-1}]$ and
\[
 F_{pK}(Z)\equiv\chi F_K(\phi(Z))\pmod{p^{r+1}} .
\]
\end{lemma}
\begin{proof}
The Legendre recurrence gives
\[
 dF_n=n w^{n-1}(-B_n+cB_{n-1}w)\frac{dw}{S},
 \qquad \frac{dw}{S}=-\frac{dZ}{\sqrt c\,Z}.
\]
The two zeros $z_i$ of $w$ are units with distinct reductions. At these points $S(z_i)=\pm1$ and $F_n(Z)=S(z_i)+O((Z-z_i)^n)$. Since $\kappa^p\equiv\beta\kappa$ and $(\sqrt c)^p\equiv\chi\sqrt c$, the map $\phi$ sends $z_i$ modulo $p$ to one of the two zeros $z_j$, with $S(z_j)=\chi S(z_i)$. In the variable $v=Z-z_i$ we have $\phi(Z)\equiv z_j+\beta v^p\bmod p$. The Taylor observation replaces $\phi(Z)$ by $z_j+\beta v^p$ in $F_K$ modulo $p^{r+1}$. Hence the difference in the lemma vanishes to order at least $pK$ at both zeros modulo $p^{r+1}$.

Multiplying by $Z^{pK}$ gives an ordinary polynomial of degree at most $2pK$. The two ideals are comaximal, so the original difference is a scalar times $w^{pK}$ modulo $p^{r+1}$. This power is invariant whereas both terms are anti-invariant, since $\phi$ commutes with inversion. As $2$ is a unit the scalar is zero.
\end{proof}

\begin{proposition}\label{inside}
For every interior disc one has
\[
 \Res\big((\sigma R_N-\chi R_K)\omega_r\big)\in p^r\OO .
\]
\end{proposition}
\begin{proof}
Take $Z=S$ in the one-root case and $Z=(X-a)/\kappa$ otherwise. In the latter case $\sigma Z\equiv\phi(Z)\bmod p$ and $\phi^2(Z)=Z^{p^2}$. In the former $\sigma Z\equiv Z^p\bmod p$. Applying \eqref{one} or Lemma~\ref{two}, then the Taylor observation, gives
\[
 \sigma R_N-\chi R_K\equiv
 \chi\big(F_K(Z^{p^2})-F_K(Z)\big)\pmod{p^{r+1}}.
\]
The right side is regular on the disc and its constant term belongs to $p^{r+1}\OO$ by reduction to $\F_{p^2}$. The coefficient in local degree $j>0$ has valuation at least $r-v_p(j)$ by differentiation. At digit $n$ of $\omega_r$ only $0\le j\le4+2n$ can contribute. Since $4+2n<p^{n+1}$, the loss $v_p(j)$ for positive $j$ is at most $n$. This proves the required precision.
\end{proof}

\section{Cusp residues and conclusion}
We check the branch of the correspondence at every cusp. Set $T=t(Y)$. The monic Hecke polynomial for $t$ at the base level has coefficients in $\Zp[t]$. Indeed the multiset of images is invariant under the base involution and has possible poles only over $t=\infty$. Integrality follows by expanding at $t=0$. Its reduction is $(T-t^p)(T^p-t)$ as before. This equation holds for $t(X),t(Y)$ by expansion at the initial cusp, since $q(u^p)=q(u)^p$.

At either zero of $t$ the branch is $T=t(q(t)^p)=t^p(1+O(t))$ by uniqueness in the completed Laurent ring. At each pole it is $t^p$ times a unit power series in $1/t$ with the same coefficients at all poles. Here are details for the latter assertion. At a base pole the $p+1$ images have growth orders in $t$ bounded by $p,1/p,\ldots,1/p$. Indeed, conjugating to cusp charts triangularizes the determinant $p$ representatives, with one diagonal ratio $p$ and $p$ ratios $1/p$, corresponding to the $p+1$ lines modulo $p$. The cusp widths agree and the pole orders are equal at the target cusps. Thus the coefficient of $T^{p+1-i}$ for $i\ge1$ has degree at most $p+(i-1)/p$. Substituting $T=t^p U$ and dividing by $t^{p(p+1)}$ gives an integral equation in $1/t,U$. At $1/t=0$ its reduction is $U^p(U-1)$. The simple solution $U=1\bmod p$ lifts in $\OO[[1/t]]$, agreeing with the specified branch by Hensel uniqueness. In both charts $t^{p^2}-t$ is invertible in the completed Laurent ring.

By the chain rule and the definition of $L_r$,
\begin{equation}\label{end}
 \Lambda=\frac{t}{pT}\frac{dT}{dt}\frac{d(X)}{d(Y)},\qquad
 Z_r=\frac{G_{<K}(t)-\Lambda^{-1}G_{<K/p}(T)}{p^{3r}} .
\end{equation}
The first factor in $\Lambda$ is an integral unit with leading term one. The ratio $d(X)/d(Y)$ is the same Laurent series in $t$ at the two zeros, with constant one, since $d=\pm1$ there and each cusp is fixed modulo $p$. At the poles $d$ has order of growth $t^\nu$, where $\nu=1/2$ in (i) and $\nu=1$ otherwise. In (i) the square of $d(X)/d(Y)$ equals $(1-64t)/(1-64T)$, with even order $p-1$ in $1/t$. The root in this chart is fixed by reduction. Thus $\Lambda$ has growth $t^{-\nu(p-1)}$ and $Z_r$ has pole order at most $K-1$ measured in $t$. Indeed the second numerator term has degree at most $\nu(p-1)+p(K/p-1)\le K-1$. These estimates may be taken after inverting $p$ since integrality was established in Lemma~\ref{bound}.

Write the differential of Proposition~\ref{inside} as
\begin{equation}\label{finalform}
 \Omega=\left(D_N^*(T)-\chi\,\frac{S(X)}{S(Y)}D_K^*(t)\right)
 Z_r\Lambda\,\frac{dT}{epT}.
\end{equation}
At a pole of $t$ the value of $S(Y)$ is $\chi$ times the value of $S(X)$. In (i) and (ii) the cusps are split and $S$ is rational. In (iii) this follows from $S=d/(\sqrt c\,t)$ and the reduction $Y\equiv X^p$. These local evaluations are legitimate since $S^2$ is a unit in the pole chart, with its root selected by reduction. Thus the parenthesis is $O(t^{-K})$ by the defining expansion of $D_n^*$. The differential has no residue there.

At both zeros of $t$, \eqref{finalform} is a single expression in $t$. For (iii) use $S(X)/S(Y)=(T/t)d(X)/d(Y)$. In the one-root cases the square of the ratio is a quotient of the same functions of $t,T$ in both charts. The sign is fixed by reduction to $S(X)^{1-p}$, a function of $t$. Each zero has ramification index $e$, so the residues agree. By \eqref{ct} the one at the initial cusp is $-\ell(Q_s)$.
\begin{proof}[Completion of the proof of Theorem~\ref{main}]
At each precision $\Omega$ is a rational differential on the $X$-line with possible poles in the discs of $\F_{p^2}$ and infinity. The sum of its disc residues is zero. For example, lift a rational representative with denominator a power of $X^{p^2}-X$ and apply the residue theorem on the projective line. Proposition~\ref{inside} and the cusp calculation give $2\ell(Q_s)\equiv0\bmod p^{s-1}$. Since $J_s=p^{3s}Q_s$, Lemma~\ref{adj} gives \eqref{eqmain}.
\end{proof}

\section{Comparison of two cuts in level eight}
We now exploit the fact that two of the modular descriptions live on the same curve. Use $H_s$ for case (i) and $E_s$ for the row $\epsilon$ of case (iii), with $m=1$ throughout this section.
\begin{theorem}\label{extra}
For every prime $p\ge5$ we have $H_1-E_1\in p^5\Zp$. At every height
\[
 H_sE_{s-1}-E_sH_{s-1}\in p^{3s+2}\Zp,\qquad s\ge1.
\]
For all these primes the error of the difference $D_s=H_s-E_s$ satisfies the stronger three-term estimate
\begin{equation}\label{differror}
 D_s-a_p(8)D_{s-1}+p^3D_{s-2}\in p^{4s}\Zp\qquad(s\ge2).
\end{equation}
\end{theorem}
We prove this in steps. For the determinant alone it suffices to gain two digits in the first cut and one in the second. The same residue calculation propagates that second gain through all higher cuts when $p\ge7$. At five we treat an additional local term.

\subsection{The common curve and the group action}
Write $z=4X$ in \eqref{XH} and put $y=\sigma z$. In this section $z$ is a global coordinate. Use subscripts $i$ and $\epsilon$ for the two systems. On the same $u$-disc, with $q_i=-u^2$ and $q_\epsilon=u$, one has
\begin{align*}
 4t_\epsilon&=z(1-z)/(1+z),&
 \Theta_i&=(1-z)\Theta_\epsilon,\\
 S_i(z)&=(z+z^{-1})/2,&
 S_\epsilon(z)&=z^{-1}+1-2/(1-z).
\end{align*}
Indeed $X_\epsilon=4(3+z)/(1-z)$ in \eqref{Xquadratic}. The two coordinates differ by a fractional linear map, so the identity follows from their constant, linear and quadratic terms at $u=0$. Substitution gives $t_\epsilon,S_\epsilon$ and the differential formulas for $h$ give the ratio of the two forms. Also $b_{*,i}=2b_{*,\epsilon}=8 f_8(u)$.

For $s=1$ we may use the residue calculation with $r=0$, $K=1$ and $L_0=1/\Theta$. Indeed $V b_*$ vanishes to order $p$ and $R_1$ has pole order one at the initial cusp, so the subtraction in \eqref{ct} is still valid. At the poles of $t$ the proof of \eqref{finalform} applies with $Z_0=1$ and at its two zeros the residues still agree. Let $\mathcal R$ be the sum of residues over the interior discs. With
\[
 B_0(z)=\frac z{1-z^2},\quad
 \Lambda_i=\frac{zy'}{py},\quad
 \omega=\Lambda_i^2 B_0(y)\frac{dz}{z^2},\qquad
 P_n(z,v)=z\big(2R_{n,i}(v)-(1-z)R_{n,\epsilon}(v)\big)
\]
we get, by subtracting the two formulas,
\begin{equation}\label{difference}
 \frac{2(H_1-E_1)}{p^3}
   =\mathcal R\big((P_p(z,y)-P_1(z,z))\omega\big).
\end{equation}
Here $R_{n,*}(v)$ means the rational function obtained in the common coordinate. The constant $a_p(8)$ cancels.

Let $g(z)=(1-z)/(1+z)$. The maps $z\mapsto-z$ and $g$ preserve the set of four cusps and commute with the chosen Frobenius branch. For the first map use $u\mapsto-u$, since $z$ is odd in $u$. The second map is the deck transformation of $t_\epsilon$, hence $W_8$. It preserves the Hecke correspondence and is defined over $\Zp$, so commutation follows by the uniqueness in Lemma~\ref{sigma}. These maps generate the order-eight group containing inversion. Under negation, inversion and $g$, respectively, the pullback of $\omega$ is $\omega$, $z^2\omega$ and $-(1+z)^2\omega/2$. For the last identity use $zg'(z)/g(z)=-2B_0(z)$ and $B_0(g(z))=1/(4B_0(z))$.

For a rational function $F(z,v)$ write
\begin{align*}
 AF(z,v)&=F(z,v)+F(-z,-v)+z^2(F(1/z,1/v)+F(-1/z,-1/v)),\\
 \Pi F(z,v)&=AF(z,v)-\tfrac12(1+z)^2 AF(g(z),g(v)).
\end{align*}
These are sums of pullbacks with the differential factors included. Hence $\mathcal R(F(z,y)\omega)=\mathcal R((\Pi F)(z,y)\omega)/8$, and likewise on the diagonal. Directly,
\[
 AP_1(z,v)=2z(v+v^{-1})+2(1-z^2)\frac{1+v^2}{1-v^2},\qquad
 \Pi P_1=0 .
\]
By \eqref{one} and Lemma~\ref{two}, $P_p(z,v)\equiv P_1(z,v^p)\bmod p$ in the common rational coordinate. Indeed $\chi=1$ here, and the affine rescaling in Lemma~\ref{two} sends the $p$-power map in $v$ to $\phi$ modulo $p$. The fractional linear maps commute with this power modulo $p$, so $\Pi P_p\equiv0\bmod p$. By integrality of $\omega$, \eqref{difference} gives $H_1-E_1\in p^4\Zp$. To gain the fifth digit we must retain the first variation of the projection.

Let $\mathcal G$ denote the group just constructed. Write $\mu_h$ for the multiplier $h^*\omega/\omega$. It is also the multiplier of
\[
 \eta_0=B_0(z)\frac{dz}{z^2}.
\]
Indeed the formulas agree for both generators. Thus $\Pi F=\sum_{h\in\mathcal G}\mu_h(z)F(hz,hv)$. Its action on a differential in $v$ includes the additional pullback factor $h'(v)$. The multipliers act on polynomials of degree at most two, regarded as sections of $\mathcal O(2)$ on the projective line.

\subsection{A covector for the interior residues}
From here until the final lifting step the residue computations are in characteristic $p$. Define
\[
 \mathcal H(z)=\sum_{k=0}^{(p-1)/2}\binom{(p-1)/2}{k}^{\!2}z^{2k},\qquad
 \ell_*(w)=(-1+4w^2+w^4,\ 4w^3,\ w^2(1+4w^2-w^4)).
\]
For a quadratic polynomial $P$ write $\langle\ell_*,P\rangle$ for the dot product with its coefficient vector in ascending order.
\begin{lemma}\label{covector}
At an interior point $a$ the residue of $P(z)\omega$ vanishes unless $\mathcal H(a)=0$. At a root it is a scalar, independent of $P$, times $\langle\ell_*(a),P\rangle$. The same rule holds if the coefficients of $P$ are regular functions of $z^p$, evaluated at $a^p$.
\end{lemma}
\begin{proof}
Put $F(x)=\sum_{n\ge0}\binom{2n}{n}^2(x/16)^n$. The classical theta parametrization gives $\Theta_i=(1-z^2)F(z^2)^2$. Lucas' congruence gives $F(z^2)\equiv\mathcal H(z)F(z^{2p})$. Hence
\[
 \omega=B_0(z^p)(1-z^{2p})^2
         \frac{dz}{z^2(1-z^2)^2\mathcal H(z)^4}.
\]
Here and below an equality of reductions follows from the expansions at the initial cusp by injectivity. The polynomial satisfies
\[
 \mathcal H''=A\mathcal H'+B\mathcal H,\qquad
 A=\frac{3z^2-1}{z(1-z^2)},\qquad B=\frac1{1-z^2},
\]
by coefficient comparison. An interior root is simple, since a zero of order at least two and less than $p$ contradicts this equation. For $j=0,1,2$ one obtains
\begin{equation}\label{resvector}
 \Res_a\frac{z^{j-2}\,dz}{(1-z^2)^2\mathcal H^4}
 =\frac{(1+a^2)\ell_{*,j}(a)}
 {6a^5(1-a^2)^5\mathcal H'(a)^4}.
\end{equation}
Indeed, in $\mathcal H(a+x)/(x\mathcal H'(a))$ the three coefficients after the constant are
\[
 \frac A2,\quad\frac{A'+A^2+B}{6},\quad
 \frac{A''+3AA'+A^3+2AB+2B'}{24}
\]
at $a$. Expanding its inverse fourth power gives \eqref{resvector}. The pole order four is less than $p$, so all regular functions of $z^p$ can be frozen at their values.
\end{proof}

\subsection{A two-variable differential identity}
We keep an independent variable $w$ until after differentiation. Put
\[
 F_i(z)=z,\qquad F_\epsilon(z)=z(1-z),\qquad
 c_i=2,\qquad c_\epsilon=-1.
\]
In the coordinate $z$ the two modular parameters are
\[
 t_i(z)=-\frac{z^2}{16(1-z^2)^2},\qquad
 t_\epsilon(z)=\frac{z(1-z)}{4(1+z)} .
\]
Define the logarithmic differentials
\[
 \gamma_i(v)=\frac{dv}{32(1-v^2)},\qquad
 \gamma_\epsilon(v)=\frac14\left(\frac3{1+v}-\frac1v-\frac1{1-v}\right)dv .
\]
For $j=i,\epsilon$ and $r\ge1$, the formulas for $R_n$ give
\begin{equation}\label{derivp}
 \frac{dR_{p^r,j}(v)}{p^r}\equiv
 \frac{\gamma_j(v)}{t_j(v)^{p^r}}\pmod p .
\end{equation}
For $i$ use \eqref{one} and $\binom{2p^r}{p^r}\equiv2$. For $\epsilon$ write $R_n=S_\epsilon\sum_{k<n}P_k(3)(4t_\epsilon)^{-k}$ with $P_k(3)$ the Legendre value, distinguished here from the bivariate $P_n$. The coefficients of $(1-6x+x^2)^{-1/2}$ satisfy $P_{p^r}(3)\equiv3$ and $P_{p^r-1}(3)\equiv1$ by factoring off $(1-6x+x^2)^{(p-1)/2}$ and iterating Frobenius. Apply the derivative in Lemma~\ref{two} in this rescaled variable.

\begin{lemma}\label{rankone}
The polynomial differential
\[
 \mathcal B(z,v,w)=
 \sum_{h\in\mathcal G}\sum_{j=i,\epsilon}
 \mu_h(z)c_j F_j(hz)\frac{h^*\gamma_j(v)}{t_j(hw)}
\]
is annihilated by $\ell_*(w)$ in its $z$ variable.
\end{lemma}
\begin{proof}
Its three coefficients are
\begin{equation}\label{rankform}
 \frac{4\{w(1-3w^2)-v(1-w^4)+v^2w(3-w^2)\}}
 {v(1-v^2)w^2(1-w^2)^2}
 (2w^3,1-w^4,-2w)\,dv .
\end{equation}
For an explicit expansion put $C=\sum_j c_j F_j(z)(\gamma_j(v)/dv)/t_j(w)$ and form
\[
 A_0=C(z,v,w)-C(-z,-v,-w)
  -\frac{z^2}{v^2}\big(C(1/z,1/v,1/w)-C(-1/z,-1/v,-1/w)\big).
\]
The remaining four terms give $(1+z)^2 A_0(gz,gv,gw)/(1+v)^2$. Adding and collecting $1,z,z^2$ yields \eqref{rankform}. The dot product with $\ell_*(w)$ is zero.
\end{proof}

\subsection{The fifth digit}
Define $Q(z,v)=(\Pi P_p)(z,v)/p\bmod p$. Division makes sense in the ring of rational functions with poles only at the four cusps in $v$, since the projection vanishes modulo $p$ and all denominators have integral unit leading coefficients. Write $Q=\sum_{j=0}^2 z^j q_j(v)$ and
\[
 L(v)=\langle\ell_*(v^p),Q(z,v)\rangle .
\]
By \eqref{derivp}, $d_v Q=\mathcal B(z,v,v^p)$. Lemma~\ref{rankone} gives $dL=0$. Since a zero derivative in characteristic $p$ permits nonconstant functions, we also need the cusp conditions.
\begin{lemma}\label{Lzero}
One has $L(v)=0$ identically.
\end{lemma}
\begin{proof}
Invariance of the average means $Q(z,v)=\mu_h(z)Q(hz,hv)$. Pairing the three transformed monomials against the covector gives, with $w=v^p$,
\[
 L(-v)=L(v),\qquad L(1/v)=w^{-6}L(v),\qquad
 L(gv)=\frac8{(1+w)^6}L(v).
\]
For example the last formula uses $\mu_g(z)g(z)^j=-(1+z)^{2-j}(1-z)^j/2$ for $0\le j\le2$.

Each $q_j$ has pole order at most $2p-1$ at the cusps by the truncation formulas. At zero, the constant coefficient in $z$ of $\Pi P_p$ is
\begin{align*}
 &R_{p,\epsilon}(1/v)+R_{p,\epsilon}(-1/v)-4R_{p,i}(gv)\\
 &\hspace{22mm}{}-R_{p,\epsilon}(-gv)-R_{p,\epsilon}(-1/(gv)).
\end{align*}
It is regular there with value $2-4+2=0$, by the signs of $S_i,S_\epsilon$ at the corresponding poles of $t_i,t_\epsilon$. Thus $q_0(0)=0$ after division as well. The factors $w^3,w^2$ multiplying $q_1,q_2$ now imply that $L$ vanishes at zero. Evenness and $dL=0$ give order at least $2p$ there. The same holds at $1,-1$ by the transformations, and the order of growth at infinity is at most $4p$. There are no further poles. The three zeros force $L=0$.
\end{proof}
After averaging \eqref{difference}, the residue determining $16(H_1-E_1)/p^4$ modulo $p$ is the sum of the interior residues of $Q(z,z^p)\omega$. At a possible pole $a$ the covector in Lemma~\ref{covector} gives $L(a^p)=0$, because $a^{p^2}=a$. Only discs over $\F_{p^2}$ occur by construction. This proves $H_1-E_1\in p^5\Zp$.

\subsection{Transport of the residue relation by trace}
For $j=i,\epsilon$ let $Z_{r,j}=\Theta_jL_{r,j}$ be the functions of Lemma~\ref{bound}, written on the common curve. The base parameter for $i$ is $-u^2$, which commutes with $V,C$ at odd primes. In characteristic $p$ set
\[
 U_{r,j}=\frac{F_j Z_{r,j}}{t_j^{p^r}}\qquad(r\ge1).
\]
The sections $U_{r,j}$ have at most simple interior poles. Each vanishes at all four cusps as a section of $\mathcal O(2)$. In fact $Z_{r,j}=O(t_j^{p^r})$ at both zero cusps by \eqref{end} and the equality of expansions there. At the poles of $t_j$ it has growth at most $t_j^{p^r-1}$. Finally $F_i=z$ vanishes at $0,\infty$ as a section, and $F_\epsilon=z(1-z)$ vanishes at $0,1$.

\begin{proposition}\label{transport}
For all $r\ge1$, the following differential in the independent variable $v$ is zero as a rational section in $z$:
\begin{equation}\label{transporteq}
 \mathcal B_r(z,v)=\sum_{h\in\mathcal G}\sum_{j=i,\epsilon}
 \mu_h(z)c_j U_{r,j}(hz)\,h^*\gamma_j(v)=0 .
\end{equation}
\end{proposition}
\begin{proof}
Fix an interior residue point $b$ and put $a=b^p$. The principal part of a section with at most a simple pole is detected by its residue against $\eta_0$, which is regular and nonzero there. We first record the identity
\begin{equation}\label{move}
 \Res_b \mu_h U_{r,j}(hz)\eta_0
 =\frac{1}{t_j(hb)^{p^r}}
   \Res_a \mu_h(z)F_j(hz) Z_{r-1,j}(hz)\omega .
\end{equation}
Indeed for the identity element the polynomial correction $Q_r$ of \eqref{rec} is regular at $b$. The other term is $z\Theta_i C L_{r-1,j}$ before division by $t_j^{p^r}$, since $F_j=z\Theta_i/\Theta_j$. Use the trace from Lemma~\ref{bound} on the common curve with $\Theta_i$ and $\Lambda_i$. In target coordinate $y$ this gives
\begin{align*}
 \Res_b (y\Theta_i C L_{r-1,j})\,B_0(y)\frac{dy}{y^2}
 &=\Res_a(\Theta_i L_{r-1,j})\,\Lambda_i B_0(y)\frac{y'}{p y}\,dz\\
 &=\Res_a F_jZ_{r-1,j}\,\omega .
\end{align*}
This trace calculation is performed on the integral lifts before reduction. Division by $t_j^{p^r}$ on the left only multiplies the residue by its value at $b$. For general $h$ apply the identity to $hb,ha$ and pull back. The multipliers for $\eta_0$ and $\omega$ are the same, proving \eqref{move}.

At $r=1$ we have $Z_{0,j}=1$, and the denominator on the right is $t_j(ha)$. Thus $\Res_b\mathcal B_1\eta_0=\Res_a\mathcal B(z,v,a)\omega$. The latter vanishes by Lemmas~\ref{covector} and \ref{rankone}. The section $\mathcal B_1$ has no poles and vanishes at the four cusps, so it is zero.

For $r\ge2$, $t_j(hb)^{p^r}=t_j(ha)^{p^{r-1}}$. In the residue on the right of \eqref{move} we may replace this scalar by $t_j(hz)^{p^{r-1}}$. The difference of the inverses has order at least $p$, while the product with $\omega$ has pole order at most five. This is valid even for $p=5$. We get $\Res_b\mathcal B_r\eta_0=\Res_a\mathcal B_{r-1}\omega=0$ by induction. Again the four zeros of a regular section of degree two imply vanishing.
\end{proof}

\subsection{The extra digit at higher cuts}
Assume $p\ge7$, $r=s-1\ge1$. We explain why a differential identity in two variables proves a congruence for truncated sums. Put
\[
 D_{r,j}(z)=\sigma R_{p^{r+1},j}-R_{p^r,j}.
\]
At a fixed interior disc with parameter $x=z-a_0$, Proposition~\ref{inside} and its proof give a regular representative of $D_{r,j}$ modulo $p^{r+1}$. Its constant term is zero to that precision, and its coefficient of degree $k>0$ has valuation at least $r-v_p(k)$. The derivative of the representative divided by $p^r$ reduces to
\[
 -\gamma_j(z)/t_j(z)^{p^r}.
\]
Indeed the first term in the regular representative is $F_{p^r}(Z^{p^2})$ in the notation of Proposition~\ref{inside}. Its derivative contains the extra factor $p^2$. The second term is handled by \eqref{derivp}.

In the residue of $F_jZ_{r,j}D_{r,j}\omega$ all digits $n\ge1$ of $F_j Z_{r,j}\omega$ contribute zero modulo $p^{r+1}$. Indeed $k\le4+2n$ by Lemma~\ref{bound} and $4+2n<p^n$ for $p\ge7$, $n\ge1$. Hence $v_p(k)\le n-1$ for positive $k$ in range. At digit zero only the terms through degree four of $D_{r,j}$ matter. Divide these by $p^r$ and reduce. The result through that degree is the negative of the local primitive of $\gamma_j$ vanishing at $a$, divided by $t_j(a)^{p^r}$. Taking this primitive only requires division by $1,2,3,4$.

Now average $\sum_j c_j F_j Z_{r,j}D_{r,j}\omega$ over the eight transformations. For each pullback the preceding calculation applies in the same local coordinate, since the transformation is regular and unramified there. We can replace $t_j(ha)^{p^r}$ by $t_j(hz)^{p^r}$ through degree four. Consequently the residue divided by $p^r$ reduces to $-1/8$ times the residue against $\omega$ of
\[
 \left.\int_{v=a}^{v=z}\mathcal B_r(z,v)\right|_{\text{through degree four in }v-a}.
\]
This notation means that we hold the first variable fixed, integrate the Taylor polynomial in $v-a$ with zero constant, and only then substitute $v=z$. The simple pole bound of the coefficients and the fourth-order bound for $\omega$ justify discarding all higher terms. By Proposition~\ref{transport} this expression vanishes.

The two-cusp calculation \eqref{finalform} identifies the sum of the unaveraged interior residues with $2p^{-3s}$ times the left side of \eqref{differror}. Averaging preserves the sum. The new divisibility by $p^{r+1}=p^s$ proves \eqref{differror}.

\subsection{The small prime}
We give details for $p=5$ since the last pole estimate has one exception. They are needed only for \eqref{differror} in arbitrary height. For the determinant bound at this prime one can instead use the direct second cut below.

In the preceding local calculation $4+2n<5^n$ still holds for $n\ge2$. At digit one the only exceptional degree is $k=5$. We show that its contribution to the sum of residues is periodic in the height after division by $5^r$ and reduction modulo five.

Let $b$ be an interior point over $\F_{25}$, $a=b^5$, and use Teichm\"uller lifts as centres, denoted by hats. Write $x=z-\hat b$. With $v$ independent, put
\[
 A_{r,b}(z;v)=
 \sum_{h,j}\frac{\mu_h(z)c_jF_j(hz)Z_{r,j}(hz)}
 { [t_j(hb)]^{5^r}}\,
 \frac{h^*\gamma_j(v)}{dv}\qquad (r\ge0).
\]
Square brackets here mean the Teichm\"uller lift of the nonzero reduction. The functions of $v$ are taken over $\Z_5$ by their displayed rational formulas. They are regular at interior values. By \eqref{transporteq}, for $r\ge1$,
\begin{equation}\label{Arorder}
 A_{r,b}\bmod5=O(x^{5^r-1}),
\end{equation}
because freezing the denominators of $\mathcal B_r$ at $b$ costs a term of order at least $5^r$ times a section with at most a simple pole. For $r=0$ the function is regular on this disc.

For $m\ge1$ the integral trace identity reads
\begin{equation}\label{Artrace}
 \Res_b x^m A_{r,b}\eta_0
 =\Res_a (y-\hat b)^m A_{r-1,a}\omega\qquad (r\ge1).
\end{equation}
Indeed apply the proof of \eqref{move} with the multiplier $x^m$ on the target and its pullback on the source before reduction. The regular polynomial correction contributes zero. The constants agree exactly since $[t_j(hb)]^{5^r}=[t_j(ha)]^{5^{r-1}}$.

Modulo $25$ the pole of $A_{r,b}$ has order at most two. To see this use \eqref{Artrace} for $m\ge2$. The two digits of $(y-\hat b)^m$ start in degrees at least $5m$ and $5m-6$ by Lemma~\ref{sigma}. The corresponding pole bounds for $\omega$ are four and six, and those for $A_{r-1,a}$ are zero and three by \eqref{Arorder} and Lemma~\ref{bound}. Thus the right side is zero modulo $25$, as required.

Define
\[
 d_{r,b}(v)=5^{-1}\Res_b x A_{r,b}\eta_0\bmod5,\qquad
 K_b=\frac{[x^{-4}](\omega/dz\bmod5)}{(\eta_0/dz)(b)} .
\]
The denominator of $K_b$ is evaluated after reduction. For $r\ge3$, \eqref{Arorder} for $r-1$ gives order at least $24$. Thus in \eqref{Artrace} for $m=1$ only the term of degree five in $y-\hat b$ modulo five, the double pole at digit one of $A_{r-1,a}$ and the fourth-order pole of $\omega$ modulo five can contribute. This gives
\[
 d_{r,b}(v)=K_a d_{r-1,a}(v).
\]

We spell out how this recurrence enters the exceptional coefficient. In the expansion of $D_{r,j}(hz)$ at $\hat b$ the degree-five coefficient divided by $5^{r-1}$ is, modulo five,
\[
 -t_j(hb)^{-5^r}\left.\frac{h^*\gamma_j(v)}{dv}\right|_{v=b^5}.
\]
Indeed differentiation multiplies that coefficient by five. The derivative formula above reduces the computation to degree four of the pulled-back logarithmic differential. For a simple fraction $1/(v-c)$ with $c\in\F_5$ this coefficient at $b$ is $(b^5-c)^{-1}$. Each pulled-back differential is a sum of such fractions with residues in $\F_5$ and has no polynomial part. The denominator involving $t_j$ is constant through degree four.

In the sum over the group, before division by eight, the exceptional contribution to the residue at $b$, divided by $5^r$, is therefore
\[
 -5^{-1}\Res_b x^5 A_{r,b}(z;\widehat{b^5})\omega
 \equiv -K_b d_{r,b}(b^5)\pmod5.
\]
The expression is independent of the lifts used for the degree-five coefficient, since the product before multiplication by $x^5$ has pole order at most five modulo five. The last equality uses \eqref{Arorder} and the double pole bound modulo $25$. This leaves only the indicated leading polar terms.

Off the roots of $\mathcal H$ one has $K_b=0$. At a root the expression of $\omega$ in Lemma~\ref{covector} gives
\[
 K_b=\left(\frac{b(1-b^2)}{\mathcal H'(b)}\right)^4,\qquad
 K_a K_b=K_b^6=1
\]
since $\F_{25}^{\times}$ has order $24$. The exceptional contribution for $r+2$ thus equals that for $r$ for every $r\ge2$. All other contributions vanish as in the proof for $p\ge7$. It suffices to start the calculation at $s=2,3,4$. For transparency, the three errors obey
\[
 v_5(D_2+2D_1)=8,\quad
 v_5(D_3+2D_2+125D_1)=13,\quad
 v_5(D_4+2D_3+125D_2)=17 .
\]
These finite calculations use \eqref{Arec}, \eqref{Brec} and the central binomial recurrence up to index $624$, reproduced by \texttt{projection.py}. This proves \eqref{differror} also at five.

\begin{proof}[Completion of the proof of Theorem~\ref{extra}]
Write $\delta_s(V)=V_s-a_p(8)V_{s-1}+p^3 V_{s-2}$ and $\Delta_s=H_sE_{s-1}-E_sH_{s-1}$. We have
\begin{equation}\label{propagate}
 \Delta_s=p^3\Delta_{s-1}+\delta_s(D)E_{s-1}-\delta_s(E)D_{s-1}.
\end{equation}
We proved $\Delta_1=D_1\in p^5\Zp$. For $p\ge7$ equation \eqref{differror} gives $\delta_2(D)\in p^8\Zp$. At $p=5$ direct summation gives the following residues modulo $5^8$:
\[
 (H_1,E_1,H_2,E_2)=(339498,267623,102129,245879).
\]
These follow by \eqref{Arec}, \eqref{Brec} and the ordinary binomial recurrence up to $n=24$, and give $\delta_2(D)\equiv0$ since $a_5(8)=-2$. Thus $\Delta_2\in p^8\Zp$. For $s\ge3$ Theorem~\ref{main} already gives both errors in $p^{4s-1}\Zp$, and $4s-1\ge3s+2$. Induction proves the determinant assertion.
\end{proof}

\begin{corollary}\label{ratios}
Suppose $a_p(8)$ is a unit. The two quotients $H_s/H_{s-1}$ and $E_s/E_{s-1}$ are congruent modulo $p^{3s+2}$. For every $p\ge5$ the determinant of the limiting columns below is divisible by $p^2$.
\end{corollary}
\begin{proof}
For the first assertion divide the determinant by the two unit cuts, using Corollary~\ref{unit}. For the second apply the limiting determinant formula below.
\end{proof}
The restricted initial cut $m=1$ matters in this argument since $Z_{0,j}=1$ entered the first step of the transport. At $m=2$ one has $H_0=17/16$ and $E_0=4$.

\subsection{Two coordinates at nonordinary primes}
Let $A=a_p(L)$, and for any of the cuts in Theorem~\ref{main} set
\[
 T=\begin{pmatrix}A&-p^3\\1&0\end{pmatrix},\quad
 v_s=\binom{H_s}{H_{s-1}},\quad W^{(s)}=T^{-s}v_s .
\]
\begin{proposition}
The sequence $W^{(s)}$ has a limit $W$ in $\Zp^2$ and $W-W^{(s)}\in p^s\Zp^2$. If $h_s$ is the first coordinate of $T^s W$, then $h_s-H_s\in p^{4s+4}\Zp$ for every $s\ge0$.
\end{proposition}
\begin{proof}
Let $\delta_s$ denote the error in \eqref{eqmain}. The increments are $T^{-s}(\delta_s,0)^{\rm t}$, of valuation at least $s-1$ since $p^3T^{-1}$ is integral. For the second claim the difference in the first coordinate is
\[
 \sum_{j\ge1}(T^{-j})_{11}\delta_{s+j}.
\]
The first summand vanishes. For $j\ge2$ the matrix entry has valuation at least $-3(j-1)$, since the first row of $T^{-1}$ is $(0,1)$. Each remaining term has valuation at least $4s+j+2$.
\end{proof}
This constructs an exact Hecke recurrence approximating the cuts, without division by a possibly nonunit cut. It records two coordinates in a specified basis. For two sequences at the same level the determinant of their limiting columns is $\lim_s p^{-3s}\Delta_s$. For instance at $p=5$ and $m=1$ the first residual digits of the rows $\alpha$ and $\gamma$ are $1$ and $3$. The limiting determinant is $1-3\bmod5$, a unit. Thus the two cuts give a basis over $\Z_5$ even though they recover the same ordinary root.

\begin{corollary}[A finite test and sharpness]\label{sharp}
For every $p\ge5$, the residue of $\Delta_s/p^{3s+2}$ modulo $p$ is independent of $s\ge2$. The bound of Theorem~\ref{extra} is attained at every height by $p=7$.
\end{corollary}
\begin{proof}
We have $D_s\in p^5\Zp$ for all $s$ by \eqref{differror} and the first cut. For $s\ge3$ the two error terms in \eqref{propagate} have valuation at least $4s$ and $4s+4$, respectively. Now $4s\ge3s+3$, which gives stability. At $p=7$, summing the first $7$ and $49$ terms gives $\Delta_1/7^5\equiv4$ and $\Delta_2/7^8\equiv5\bmod7$. This proves sharpness.
\end{proof}
In particular the primes with a persistent extra digit from height two on are detected by a single finite sum. For $p\ge5$ with $p\mid a_p(8)$ we have the simpler criterion $\Delta_2/p^8\equiv\Delta_1/p^5\bmod p$, since $p\mid E_1$ in \eqref{propagate}. At five, direct summation gives $\Delta_2/5^9\equiv3\bmod5$. Since $v_5(\delta_3(D))=13$ and $4s\ge3s+4$ for $s\ge4$, equation \eqref{propagate} yields $\Delta_s/5^{3s+3}\equiv3\bmod5$ for every $s\ge2$. This test does not settle infinitude.

\section{An integral congruence module and a varying trace}\label{traceparameter}
Fix the level-eight pair at $m=1$, write $A=a_p(8)$, and extend both sequences by $X_{-1}=0$. Define
\[
 d_p=\frac{D_1}{p^5}\bmod p,\qquad u_p=\frac{D_2-A D_1}{p^8}\bmod p,
 \qquad \mathcal E_p=\frac{\Delta_2}{p^8}\bmod p .
\]
We call $p$ exceptional if $\mathcal E_p=0$. This definition uses two finite sums. The exceptional condition for a fixed real orbit in \cite{PG02} involves another polynomial and another parameter.

Write $\Zp\langle T\rangle$ for power series with coefficients in $\Zp$ tending to zero. Let $\mathscr R=\Zp[x]/(x^2-Ax+p^3)$, viewed as a free module on $1,-x$. Its integral structure is important even when its reduction is nonreduced. In the restricted power series ring set
\[
 N_X(x)=1+\sum_{j\ge1}\frac{\delta_j(X)}{p^{3j}}x^j,\qquad
 G(x)=\frac{N_H(x)-N_E(x)}{p^2}.
\]
The coefficients in positive degree have valuations at least $j-1$ for $N_X$ and at least $\max(0,j-2)$ for $G$, by Theorems~\ref{main} and \ref{extra}. Equivalently $N_X(p^3z)$ is the product of the Euler polynomial $1-Az+p^3z^2$ with the height series $\sum X_jz^j$. Define two elements of $\mathscr R$ by
\[
 z_X=N_X(x)\bmod (x^2-Ax+p^3),\qquad
 \mathscr C_p=\mathscr R/(\Zp z_E+\Zp z_H).
\]
Here the quotient is taken in the category of $\Zp$-modules. The span need not be an ideal. This is a module attached to the specified Hecke recurrence and its two integral inputs.

\begin{theorem}\label{contact}
Let $\operatorname{Fitt}_0$ denote the ideal of maximal presentation minors with as many columns as generators (using relations as rows). The module $\mathscr C_p$ is cyclic. There is a series $\mathscr B_p(T)\in\Zp\langle T\rangle$ with
\begin{align}
 \mathscr B_p(T)&\equiv d_p+u_pT\pmod p,\\
 \operatorname{Fitt}_0(\mathscr C_p)&=(p^2\mathscr B_p(A)),\qquad
 \mathscr B_p(A)=\lim_{s\to\infty}\frac{\Delta_s}{p^{3s+2}} .
\end{align}
For $s\ge2$ the normalized determinant agrees with the limit modulo $p^{s-1}$. In particular
\[
 \mathcal E_p=d_p+A u_p.
\]
Exceptionality is equivalent to $\mathscr C_p$ admitting a quotient $\Z/p^3\Z$. If $u_p\ne0$, the series $\mathscr B_p$ has a unique zero $\tau_p\in\Zp$ and
\[
 \mathscr C_p\simeq\Zp/(p^2(A-\tau_p)),\qquad
 \tau_p\equiv-d_p/u_p\pmod p .
\]
These statements include $p\mid A$.
\end{theorem}
\begin{proof}
Identify a column $(h,k)^{\rm t}$ with $h-xk$. The matrix $p^3T_0^{-1}$, for $T_0=\left(\begin{smallmatrix}A&-p^3\\1&0\end{smallmatrix}\right)$, acts by multiplication by $x$. The increments of the limiting columns therefore sum precisely to $z_X$. Its first coordinate is $1\bmod p^3$, since the constant coordinate of every positive power of $x$ is divisible by $p^3$. Either column is primitive. Eliminate one generator of $\mathscr R$ to obtain cyclicity and the determinant formula for the zeroth Fitting ideal.

For the asserted interpolation use the symmetric divided difference
\begin{equation}\label{bez}
 \mathscr B_p(T)=
 \frac{G(x)N_E(y)-G(y)N_E(x)}{x-y},
 \qquad x+y=T,\quad xy=p^3 .
\end{equation}
This expression means polynomial division before specialization, including at a double root. For $i>j$ each antisymmetric pair of monomials gives $(p^3)^j S_{i-j-1}(T)$ where $S_0=1$, $S_1=T$ and $S_{l+2}=T S_{l+1}-p^3S_l$. These polynomials have integral coefficients and the two restricted series ensure convergence in the Gauss norm. Substituting $G\equiv d_p x+u_p x^2$, $N_E\equiv1+c x$, with $c=(E_1-A)/p^3\bmod p$, proves the reduction since the cross term contains $xy$.

At $T=A$ replace each series by its linear remainder in $\mathscr R$. Formula~\eqref{bez} gives the oriented determinant of $z_H,z_E$ divided by $p^2$. Indeed for two remainders $a-bx$ and $c-dx$ the divided difference is $ad-bc$. On applying the finite matrix $T_0^{-s}$ the determinant is $p^{-3s}\Delta_s$. By \eqref{propagate} the increment of its normalization by $p^2$ at $j\ge3$ belongs to $p^{j-2}\Zp$, proving the precision claim.

Finally a series congruent to $d_p+u_pT$ with unit slope is an isometry of $\Zp$ onto itself. Differences factor by $T_1-T_2$ with remaining factor $u_p\bmod p$, and successive lifting gives surjectivity. Factoring at the unique zero gives a unit in the restricted series ring times $T-\tau_p$. This proves the last assertion.
\end{proof}

The construction varies the quadratic relation while keeping the numerator series fixed at the actual trace $A$. The root $\tau_p$ is consequently computed from the two cuts and the Hecke action. It is not an independent modular eigenvalue. The interpretation differs from testing whether either individual numerator vanishes at a unit root. For example, at an ordinary prime the reduction of $z_E$ at the unit root is $1+A c$. This vanishes at $197$, $577$ and $2957$, while $\mathcal E_{2957}=181$ and $\mathcal E_{197}=\mathcal E_{577}=0$.

\begin{corollary}[A logarithm on the unit locus]\label{logtor}
If $1+Ac\ne0$ in $\F_p$, then $U=z_H/z_E\in1+p^2\mathscr R$. Let $[x]$ denote the linear coefficient in the basis $1,x$. Then
\[
 \mathcal E_p=(1+Ac)[x]\frac{\log U}{p^2}\pmod p .
\]
More generally for $r\ge0$, $\mathscr B_p(A)\in p^r\Zp$ if and only if the class of $U$ in $(1+p\mathscr R)/(1+p\Zp)$ is a $p^{r+1}$-st power.
\end{corollary}
\begin{proof}
Multiplication by $z_E$ has determinant $\operatorname{Norm}(z_E)\equiv1+Ac$. Thus $z_E$ is invertible under the stated condition and
$p^2\mathscr B_p(A)=\operatorname{Norm}(z_E)[x]U$.
Write $U=b(1+t x)$ with $b\in1+p^2\Zp$ and $t\in p^2\Zp$. If $t\ne0$, then $[x]\log U=t(1+O(p^2))$, by the convergent logarithm series. For $t=0$ both linear coefficients vanish. The logarithm and exponential identify the indicated quotient with $p\Zp$ by linear coefficient. This gives both assertions.
\end{proof}

This logarithm takes place in a local quadratic order. No comparison with the regulator of an algebraic cycle is needed for it. For the ordinary split order it is equivalent to comparing the two values of the quotient at the two roots. At a nonordinary prime neither evaluation in the residue field by itself records the linear term of the dual numbers.

\subsection{The horizontal question}
The preceding results give an exact local invariant. To see the distinction between fixed-prime control and a theorem across primes, one can impose all the stated error bounds at once, even on two integral series of polynomial coefficient growth.

\begin{proposition}\label{arbitrary}
Fix the traces $A_p=a_p(8)$ for every $p\ge5$. Given any $e_p\in\F_p$, there exist two series in $\Z[[z]]$ with polynomially bounded coefficients, constant term one, whose cuts of lengths $p^s$ satisfy the bounds of Theorems~\ref{main} and \ref{extra} with traces $A_p$ and have normalized residual determinants $e_p$ at $m=1$. Here the individual three-term bound holds for \emph{all} multipliers $m$, and the comparison bounds are required at $m=1$ as in Theorem~\ref{extra}. One can require $u_p=1$ for all $p$.
\end{proposition}
\begin{proof}
Prescribe the partial sums at length one to be one. Along each prime-power chain let the second sequence follow the exact recurrence from $E_{-1}=0,E_0=1$. Set $D_0=0$, $D_1=p^5 r_p$ with $0\le r_p<p$ lifting $e_p-A_p$, and $D_2=A_p D_1+p^8$. Follow the exact recurrence for $D$ thereafter. Put $H=E+D$. The determinant and error assertions follow by direct substitution. Extend the two prescribed partial-sum functions separately by multiplicativity on coprime arguments, taking value one on powers of $2$ and $3$. Thus for $m=p^t m_0$, $p\nmid m_0$, the cut at $mp^s$ is $X_{s+t}X(m_0)$ for either local sequence $X$. For $s\ge2$ the error is $X(m_0)\delta_{s+t}(X)$, divisible by $p^{4s-1}$. At $s=1$ one discards the term $p^3 X_{t-1}$, harmless modulo $p^3$ even for $t>0$. This proves the full multiplier assertion. For $m=1$, $\Delta_2=p^8(A_p+r_p)$ and $\Delta_s=p^3\Delta_{s-1}$ for $s\ge3$.
The coefficient bound for a fixed cusp form gives a constant $C$ such that the local initial data and recurrence yield $|X_s|\le p^{Cs}$ uniformly for $s\ge1$, after increasing $C$ to absorb the two summands at each step. Multiplying gives $|X(n)|\le n^C$. Take first differences $X(n+1)-X(n)$, with $X(0)=0$, to obtain the required coefficients.
\end{proof}

This proposition concerns the recurrence estimates alone, even with every multiplier in the individual congruences. It preserves neither the two Laurent polynomials nor the modular parametrizations. A proof of infinitude must use additional information across primes. For instance, under independent uniform sampling of residual digits, divergence of $\sum_p1/p$ gives infinitely many zeros almost surely by Borel--Cantelli. Such sampling is an assumption about a different, random problem. Neither the fixed-prime lifting argument nor the data below establish it for these periods.

\subsection{A residue test using truncations of length at most \(p\)}\label{sec:jets}
We give a second expression for the stable digit \(\Delta_2/p^8\bmod p\). It replaces a cut of length \(p^2\) by a sum of local residues. Its ingredients are the Hasse polynomial, a harmonic correction and the two polynomials from the first cut. The reduction in truncation length concerns the input to the formula. We make no claim about its running time.

For \(j=i,\epsilon\), write \(R_{n,j}=\mathfrak f_{n,j}(V_j)\) in the coordinates used in \eqref{one} and Lemma~\ref{two}. Thus \(V_i=S_i\), \(V_\epsilon=(X_\epsilon-a)/\kappa\), and in each coordinate \(V\) put
\[
 w_i=1-V^2,\qquad w_\epsilon=1/(ct_\epsilon),\qquad
 \phi_i(V)=V^p,\qquad \phi_\epsilon(V)=\beta V^p .
\]
The functions \(w_j\) are expressed in the indicated \(V\)-coordinate. Both signs \(\chi\) are \(1\). In the following lemma suppress the index \(j\).

\begin{lemma}\label{lem:jetinter}
For \(n=p^r,\ r\ge0\), in the corresponding polynomial or Laurent polynomial ring,
\begin{equation}\label{eq:jetinter}
 \mathfrak f_{pn}(V)-\mathfrak f_n(\phi V)
 \equiv n w(V)^{p(n-1)}
       \big(\mathfrak f_p(V)-\mathfrak f_1(\phi V)\big)
                         \pmod {p^{r+2}} .
\end{equation}
\end{lemma}
\begin{proof}
The two derivative formulas give
\[
               \mathfrak f_n'/n\equiv w^{n-1}\mathfrak f_1'\pmod p .
\]
For the second coordinate this uses \(B_n\equiv B_1\), \(B_{n-1}\equiv1\), as in the proof of \eqref{derivp}. At a zero \(b\) of \(w\), write \(u=V-b\) and take the zero \(b'\) reducing to \(\phi(b)\). Put \(V_0=b'+\beta u^p\), using \(\beta=1\) in the first coordinate. Then \(\phi V-V_0\in p\OO[[u]]\) and the signs of the radical at \(b,b'\) agree. Thus \(\mathfrak f_{pn}(V)-\mathfrak f_n(V_0)\) is \(O(u^{pn})\), and \(\mathfrak f_p(V)-\mathfrak f_1(V_0)\) is \(O(u^p)\). Taylor expansion between \(V_0\) and \(\phi V\) leaves only the linear terms modulo \(p^{r+2}\), since terms of degree \(k\ge2\) for \(\mathfrak f_n\) cost at least \(r+k-v_p(k)\). For \(\mathfrak f_1\) the factor \(n\) supplies \(r\) digits. The linear terms agree by the derivative congruence and \(w(V_0)\equiv w(V)^p\bmod p\).

Consequently the difference of the two sides of \eqref{eq:jetinter} vanishes to order \(pn\) at each zero modulo \(p^{r+2}\). In the first coordinate the degree is at most \(2pn-1\). In the second, exponents lie in \([-pn,pn]\), so the difference can only be a scalar multiple of \(w^{pn}\). Anti-invariance under inversion makes this scalar zero.
\end{proof}

Define the following regular expression on each interior disc, with \(V=V_j(z)\) and the same index convention,
\begin{equation}\label{eq:jetregular}
 \begin{aligned}
 J_{r,j}(z)={}&\mathfrak f_n(V^{p^2})-\mathfrak f_n(V)\\
 &+ n w(\phi V)^{p(n-1)}
      \big(\mathfrak f_p(\phi V)-\mathfrak f_1(V^{p^2})\big).
 \end{aligned}
\end{equation}
Indeed \(\sigma V\equiv\phi V\bmod p\), whence \(\phi(\sigma V)\equiv V^{p^2}\bmod p^2\). Substituting \(\sigma V\) in \eqref{eq:jetinter} and using \(n\mid\mathfrak f_n'\) gives
\begin{equation}\label{eq:jetreplace}
     \sigma R_{pn,j}-R_{n,j}\equiv J_{r,j}\pmod {p^{r+2}}.
\end{equation}
In particular the constant coefficient at an integral lift of any interior point over \(\F_{p^2}\) is divisible by \(p^{r+1}\). For \(r=1\), all coefficients of degrees \(1,\ldots,p-1\) agree modulo \(p^3\) with those of \(-R_{p,j}\). To see this, the derivative of the first term of \eqref{eq:jetregular} has a factor \(p^3\). In the second line the parenthesis is divisible by \(p\) and its derivative by \(p^2\), while the derivative of the power of \(w\) is divisible by \(p\).

\begin{proposition}\label{prop:jetformula}
Assume \(p\ge11\). Put \(D_1=H_1-E_1\), \(a_p=a_p(8)\), and use \([J_{1,j}]_{b,\le6}\) for the Taylor polynomial through degree six at the Teichm\"uller lift of \(b\). With \(U_j=F_j Z_{1,j}/t_j^p\) taken integrally, the stable digit satisfies
\begin{equation}\label{eq:jetdigit}
 \frac{\Delta_2}{p^8}\equiv
 \frac{D_1}{p^5}
 +\frac{a_p}{2p^2}\sum_{\mathcal H(b)=0}\Res_b
 \left(\sum_{j=i,\epsilon} c_j t_j^p U_j[J_{1,j}]_{b,\le6}\right)
 \omega\pmod p .
\end{equation}
In this expression the sum of residues is divided only after summation. It suffices to compute \(U_j,\omega\bmod p^2\), and all entries can be recovered from polynomials of truncation length at most \(p\) and their Frobenius substitutions.
\end{proposition}
\begin{proof}
Equation \eqref{propagate} gives
\(\Delta_2/p^8\equiv D_1/p^5+a_p\delta_2(D)/p^8\bmod p\).
By the two-cusp calculation, \(2\delta_2(D)/p^6\) is the sum of interior residues against \(\omega\) with coefficients \(c_jF_jZ_{1,j}D_{1,j}\). Apply \eqref{eq:jetreplace}. At digits \(0,1,2\) of \(F_j Z_{1,j}\omega\), the Taylor degrees needed are at most \(4,6,8\). Every coefficient of \(J_{1,j}\) through degree eight is divisible by \(p\), since \(8<p\). Thus the last digit of the differential contributes zero modulo \(p^3\), and degrees above six may be discarded. We prove the remaining assertions, including the restriction of the sum to the roots of \(\mathcal H\), by an explicit reconstruction.

Write \(y=z^p(1+pR(z))\bmod p^2\). The reduction of \(R\) is determined by
\begin{equation}\label{eq:jetfrobenius}
 R'(z)=\frac1z\left(\frac{(1-z^2)^{p-1}}{\mathcal H(z)^2}-1\right),
 \qquad R(0)=-q_p(4),\qquad
 q_p(d)=\frac{d^{p-1}-1}{p}.
\end{equation}
Indeed \(\Lambda_i=zy'/(py)\) gives the derivative by Lucas' congruence for \(\Theta_i\). The expansion \(z=4u+\cdots\) gives the initial value. The function \(R\) has at most simple poles at nonzero finite points by Lemma~\ref{sigma}, is regular at zero, and is regular at infinity by inversion. Hence its poles occur only at the roots of \(\mathcal H\). These roots lie over \(\F_{p^2}\), also seen from the formula for \(\Lambda_i\bmod p\) in \(\cA/p\). The coefficient of each simple fraction is the negative of the double-pole coefficient in the displayed derivative. The remaining constant is fixed at zero. This recovers \(R\) without an ambiguity from \(p\)-th powers.

For the extra precision on the derivative, use the series \(F(U)\) of Lemma~\ref{covector} and put
\[
 \begin{aligned}
 A_d'&=\binom{2d}{d}^2/16^d,\qquad h=(p-1)/2,\qquad
 H(U)=\sum_{d=0}^h A_d' U^d,\\
 I(U)&=\sum_{d=0}^h A_d'
 \left(4\sum_{k=d+1}^{2d}k^{-1}-q_p(16)\right)U^d .
 \end{aligned}
\]
In particular \(H(z^2)\equiv\mathcal H(z)\bmod p\). Separating \(d+pm\) in \(F\) gives
\[
 F(U)\equiv H(U)F(U^p)+p I(U)U^p F'(U^p)\pmod{p^2}.
\]
For \(d>h\) a carry makes the squared coefficient zero modulo \(p^2\). For \(d\le h\), first remove the multiples of \(p\) in \(\binom{2pm}{pm}\). Each complete block of units has product \((p-1)!\bmod p^2\) since the sum of the inverses of the units vanishes modulo \(p\), so the remaining ratio of unit products is \(1\bmod p^2\). The shifts by \(d\) give the correction \(4pm\sum_{k=d+1}^{2d}k^{-1}\), and the power of \(16\) gives \(-pm q_p(16)\). This proves the formula. Since \(F'/F\equiv H'/H\bmod p\), putting \(U=z^2\), \(W=U^p\) now gives
\begin{equation}\label{eq:jetlambda}
 \Lambda_i\equiv\frac{1-y^2}{(1-U)H(U)^2}
 \left[1+2\left(y^2-W-pW\frac{I(U)}{H(U)}\right)
                          \frac{H'(W)}{H(W)}\right]\pmod{p^2}.
\end{equation}
Here one Taylor expands \(F(y^2)\) at \(W\) before taking the ratio of theta series. The identity holds by expansion at zero. Thus \(\omega\) is known to the required precision, with possible interior poles only at roots of \(\mathcal H\).

Finally take \(a=b^p\) and use hats for integral centres. For \(k=0,1,2\), the trace identity before reduction gives
\[
 \Res_b (z-\hat b)^k U_j\,\eta_0
      =\Res_a (y-\hat b)^k t_j(y)^{-p} F_j(z)\,\omega .
\]
This is the calculation of \eqref{move} with the full multiplier pulled back, since the polynomial correction is regular. By Lemma~\ref{bound} the pole order of \(U_j\) modulo \(p^2\) is at most three. As \(\eta_0\) is regular and nonzero there, the three residues determine the entire principal part, which vanishes off the roots of \(\mathcal H\). The sections \(U_j\) vanish at all four cusps even at this precision by \eqref{end}. Subtracting the principal parts leaves a polynomial of degree at most two, determined by the values at the three finite cusps. This completes the reconstruction and proves \eqref{eq:jetdigit}.
\end{proof}

The criterion is a trace over a set of points varying with \(p\). Its vanishing is a cancellation condition on the sum. In particular a nonzero individual residue does not establish that the digit is nonzero. The formula gives no fixed finite extension of \(\Q\) whose splitting law would decide the vanishing, and leaves infinitude open.

\section{The numerical motive at a good prime}\label{motivic}

Two related constructions concern the same cuts. The companion study \cite{PG20} uses Eisenstein residues and a modular projector. It assumes the height bounds proved here when it passes to the completed quotient. The comparison with twists in \cite{PG21} tests the role of the full height assumptions under perturbation. Here we work directly with a rigid threefold, finite sets of translations and the trace form. The two Frobenius orders agree by their marked generators and polynomial. This alone does not furnish an isomorphism of the underlying motives.

The order in Theorem~\ref{contact} can be specified without using a companion matrix. We first identify the ambient motive and then construct the two elements of its endomorphism algebra. There is a distinction between a correspondence on a reduction and one defined in characteristic zero.

Let $Y$ be a smooth projective rigid Calabi--Yau model over $\Q$ of the Fermi threefold
\[
 \sum_{j=1}^4(t_j+t_j^{-1})=0.
\]
We use the level-eight modularity theorem \cite{ao} and the description of the type $T_{70}$ model in \cite[\S2.1]{cm}. Its middle cohomology has dimension two and at good primes the characteristic polynomial of geometric Frobenius is $P_p(x)=x^2-Ax+p^3$, where $A=a_p(8)$. We use the convention that the Frobenius correspondence $\pi$ acts by pullback with this polynomial. Fix $p\ge5$ of good reduction for the chosen model. Let $M_p=h^3(Y_{\F_p})$ in numerical motives over $\F_p$ with rational coefficients, using the algebraic degree-three projector of Katz and Messing \cite{km}. Write
\[
 \Lambda_p=\Zp\,1+\Zp\,\pi\ \subset\
 \operatorname{End}(M_p)\otimes_\Q\Qp .
\]
Here the subscript $p$ on the motive denotes the base field, and the completion is on coefficients. No integral category of numerical motives is required.

\begin{theorem}\label{numreal}
The endomorphism algebra of $M_p$ is $\Q[\pi]\simeq\Q[x]/P_p$. Under $x\mapsto\pi$ the order $\mathscr R$ identifies with $\Lambda_p$. For $X=H,E$ put
\begin{equation}\label{numcycle}
 Z_{X,s}=\left(\frac{\pi}{p^3}\right)^s
          (X_s\,1-X_{s-1}\pi),\qquad s\ge0 .
\end{equation}
These rational numerical correspondences lie in $\Lambda_p$ after extension of scalars and converge there to $Z_X$. There is a natural isomorphism of $\Zp$-modules
\[
 \mathscr C_p\simeq
 \Lambda_p/(\Zp Z_H+\Zp Z_E).
\]
This construction commutes with transport by any isomorphism of the middle numerical motives over $\F_p$.
\end{theorem}

\begin{proof}
Write $e_3$ for the projector. In an auxiliary $\ell$-adic cohomology, $\ell\ne p$, every sandwiched correspondence $e_3 C e_3$ over $\F_p$ acts on the middle cohomology by a matrix commuting with $\pi$. The roots are distinct since $A^2=4p^3$ is impossible. Thus the centralizer has basis $1,\pi$. The coefficients of the matrix in this basis are rational. Indeed its traces against $1,\pi$ are rational by the correspondence trace formula, with the minus sign for degree three, and the determinant of the trace matrix is
\[
 \det\begin{pmatrix}2&A\\ A&A^2-2p^3\end{pmatrix}=A^2-4p^3\ne0.
\]
Subtract the resulting rational linear combination. Its action is zero in every degree because of the projectors, so its class is homologically trivial by K\"unneth and duality, hence numerically trivial. Conversely a numerically trivial combination has both traces zero by intersection with the corresponding transposed cycles. This proves the assertion about numerical equivalence without assuming a realization functor on all numerical motives.

Since $\pi(A-\pi)=p^3$, subtraction gives
\[
 Z_{X,s}-Z_{X,s-1}=\frac{\delta_s(X)}{p^{3s}}\pi^s .
\]
These increments lie in $p^{s-1}\Lambda_p$. Summing identifies the limit with $N_X(\pi)$, including the constant term $1$. This proves the quotient formula. Correspondences over the ground field intertwine the Frobenius actions, so conjugation transports both the order and the marked elements.
\end{proof}

\begin{corollary}[An intersection test]\label{intersection}
Write $\operatorname{tr}$ for ordinary trace in degree three, and set
$G_s=(\operatorname{tr}(Z_{X,s}Z_{Y,s}))_{X,Y=H,E}$. Then
\[
 \det G_s=(A^2-4p^3)\left(\frac{\Delta_s}{p^{3s}}\right)^2.
\]
In particular the exception is equivalent to
$v_p(\det G_2)\ge v_p(A^2-4p^3)+6$. The two traces in each row can be calculated as signed intersections of correspondences.
\end{corollary}
\begin{proof}
In the basis $1,-\pi$ the columns before multiplication by $(\pi/p^3)^s$ have determinant $\Delta_s$. The common multiplication has determinant $p^{-3s}$. Apply the change of basis to the trace pairing in the preceding proof and use Corollary~\ref{sharp}.
\end{proof}

\subsection{Where the integral order comes from}
Let $L=H^3_{\mathrm{cris}}(Y_{\F_p}/\Zp)/\mathrm{torsion}$, and let $\Phi$ denote crystalline Frobenius. The characteristic polynomial is again $P_p$ by \cite{km}. Use this to represent $\Lambda_p$ by $1,\Phi$.

\begin{proposition}\label{lattice}
If $\Phi\bmod p$ is nonscalar on $L/pL$, then
\[
 \Lambda_p=\operatorname{End}_{\Zp[\Phi]}(L).
\]
This holds at every ordinary good prime and at all but finitely many good primes without an ordinarity assumption.
\end{proposition}
\begin{proof}
A nonscalar endomorphism of a two-dimensional vector space has a cyclic vector. Lift one to $v\in L$. Then $v,\Phi v$ form a basis. The image of $v$ determines every commuting map, and every possible image is attained by an element of $\Zp[\Phi]$. At an ordinary prime the two residual eigenvalues are distinct.

For the last assertion spread out the smooth projective model, inverting finitely many primes so that de Rham and Hodge cohomology are locally free and commute with base change. This is possible by properness and generic freeness. At such a prime crystalline comparison with a smooth lift identifies $L/pL$ with $H^3_{\rm dR}(Y_{\F_p})$ and the reduction of $\Phi$ with absolute Frobenius on de Rham cohomology \cite{cris}. It factors as
\[
 H^3_{\rm dR}\longrightarrow H^3(\mathcal O)
 \xrightarrow{\,F\,} H^3_{\rm dR}.
\]
The first map is onto by Hodge degeneration. The second is injective by the degree-zero summand of the Deligne--Illusie decomposition \cite{di}, since the lift exists and $3<p$. The middle space has dimension one, so this endomorphism of a plane has rank one.
\end{proof}

Thus at these primes the quotient can be taken inside the full integral Frobenius centralizer. Even without the hypothesis the specified order and Theorem~\ref{numreal} still apply. We make no assertion that every element of the completed order is a single algebraic cycle with rational coefficients.

\subsection{Two fixed translation operators}
The construction of the marked elements can start with coefficients over $\Z[1/2]$ independent of $p$. In four variables put
\begin{align*}
 K_H&=\prod_{j=1}^4\frac{2+x_j+x_j^{-1}}4,\\
 K_E&=\frac{(1+x_1(1+x_2)^2)(1+x_1^{-1}(1+x_3)^2)}
                 {4x_2 x_3}\,(3+2x_4+x_4^{-1}).
\end{align*}
For $N\ge1$ take the constant finite scheme $G_N=(\Z/N\Z)^4$ and its Artin motive. Let $T_{X,N}$ be the linear combination of translations on its point basis given by $K_X$, and $e$ the origin. The translation operators commute with pushforward under $G_{N'}\to G_N$ whenever $N\mid N'$. Write $e^\vee$ for the projection onto the origin.

\begin{proposition}\label{artin}
The two cuts at $m=1$ satisfy
\[
 X_s=e^\vee\left(\sum_{j=0}^{p^s-1} T_{X,p^s}^{\,j}\right)e .
\]
Thus each finite approximation in \eqref{numcycle} is obtained by taking matrix entries of translations on finite sets, tensoring with the middle motive and applying rational Frobenius correspondences.
\end{proposition}
\begin{proof}
All exponents of $K_X^j$ lie in $[-j,j]^4$. For $j<N$ the only exponent reducing to the origin is zero. For $K_H$ the constant term is $\binom{2j}j^4/256^j$. For $K_E$ equality of the two indices selected by $x_1$ gives $\sum_k\binom jk^2\binom{2k}j^2=A_j$. The constant term of $(3+2x_4+x_4^{-1})^j$ is $P_j(3)$, as is seen by factoring the Laurent polynomial as $(1+2x_4)(1+x_4^{-1})$. The binomial formula for $A_j$ is the level-eight formula in \cite[\S9.9]{be}.
\end{proof}

This is a construction from a system of Artin motives. Both the truncation and the projection depend on the level. The two operators alone do not define two fixed endomorphisms of the characteristic-zero threefold.

\begin{proposition}[Obstruction to fixed endomorphisms]\label{globalob}
Every self-correspondence of $Y_{\overline{\Q}}$ acts by a scalar on its third $2$-adic cohomology. In particular two fixed algebraic self-correspondences cannot specialize to independent elements of the rational Frobenius algebra on middle cohomology at a good prime where both specialize.
\end{proposition}
\begin{proof}
A correspondence descends to a number field. Its action commutes with an open subgroup of the Galois group, hence with positive powers of the Frobenius elements at $5$ and $17$. For the level-eight representation the traces there are $-2$ and $50$, respectively \cite{ao,cm}. The eigenvalues at each prime have distinct $p$-adic valuations $0,3$, so no positive power becomes scalar. Each power has the same centralizer as its Frobenius. The discriminants are
\[
 -496=16(-31),\qquad -17152=256(-67).
\]
The first is a square in $\Q_2$ and the second is not, by the odd parts modulo eight. A split quadratic algebra and a quadratic field in $M_2(\Q_2)$ intersect only in scalars. The last claim follows by smooth proper base change and compatibility with cycle classes wherever the correspondences specialize.
\end{proof}

The obstruction is on pure middle-cohomology endomorphisms. It leaves room for classes in a relative extension or a regulator with a varying local comparison. It also explains the role of the reduction in \eqref{numcycle}.

\section{The opposite cusp and a primitive of the Domb period}
The leading coefficient at a pole gives a second consequence of the same Hecke construction. This time there is no summation. For the Ap\'ery row the shifted index occurs in the classical supercongruence of Beukers and its multivariate extension by Straub \cite{straub}. We give a uniform derivation for all five quadratic rows.

\begin{proposition}\label{opposite}
For the data of Table~\ref{par}, put $\chi=(\frac cp)$. If $N=mp^s$ and $K=N/p$, $s\ge1$, then
\[
 \frac{A_{N-1}}{c^{N-1}}\equiv
 \chi\,\frac{A_{K-1}}{c^{K-1}}\pmod{p^{3s}} .
\]
\end{proposition}
\begin{proof}
At a pole of $t$ write $T=C_\infty t^p+O(t^{p-1})$ for the branch in Section~8. We claim $C_\infty=c^{p-1}$. In the monic Hecke equation, the growth bounds of Section~8 imply that only the leading monomial and the coefficient of $T^p$ contribute at degree $p(p+1)$ after setting $T=t^p U$. Hence $C_\infty$ is rational, since the equation has rational coefficients. It is $1$ modulo $p$ by the branch choice.

To compute its absolute value, normalize a cusp chart to width one. If the initial cusp has denominator $v$ and width $w=L/\gcd(L,v^2)$ before normalization, the absolute value of the leading coefficient of $f_L=\prod\eta_j^{r_j}$ in this chart is
\[
 w^2\prod_{j\mid L}(\gcd(j,v)/j)^{r_j/2}=1.
\]
The formula follows by applying the eta transformation to $j\tau$ at the cusp and factoring the chart matrix into a unimodular and an upper triangular matrix. The diagonal entries of the latter before width scaling are $\gcd(j,v)$ and $j/\gcd(j,v)$. The last equality follows directly for the three eta products. Squaring the logarithmic derivative in the chart, $(\partial t/t)^2=\Theta^2\Delta(t)=f_L\Delta(t)/t$, shows that the leading coefficient of $t$ has absolute value $1/|c|$. Here the left side has constant term one at a simple pole. The unique branch with growth $t^p$ changes the local parameter to a root of unity times its $p$-th power and the target is again a pole. Consequently $|C_\infty|=|c|^{p-1}$. The congruence modulo $p$ fixes the sign.

At the poles $S(Y)/S(X)$ has constant term $\chi$. By \eqref{end}, $\Lambda^{-1}$ thus has leading term $\chi C_\infty t^{p-1}$. Compare the terms in $t^{N-1}$ in
\[
 p^{3s}Z_s=G_{<N}(t)-\Lambda^{-1}G_{<K}(T).
\]
The left side is divisible by $p^{3s}$ by Lemma~\ref{bound}, since $1/t$ is an integral local parameter with unit derivative at either pole by \eqref{Xquadratic}. The leading difference on the right is $A_{N-1}-\chi C_\infty^K A_{K-1}$.
\end{proof}
\begin{corollary}\label{primitiveD}
For the primitive
\[
 J(t)=\frac12\sum_{n\ge0}\frac{D_n}{64^n(n+1)}t^{n+1}
\]
one has $[t^{mp^s}](J(t)-p^{-1}J(t^p))\in p^{2s}\Zp$ for $m\ge1$, $s\ge1$. Among constants $u\in\Qp$ only $u=p^{-1}$ makes $J(t)-uJ(t^p)$ bounded.
\end{corollary}
\begin{proof}
For $p\nmid m$ use Proposition~\ref{opposite} for $\alpha$ and divide by $2mp^s$. The two signs from $A_n=(-1)^nD_n$ agree. Absorb any further factors of $p$ into $s$. At indices prime to $p$ the coefficient is integral. Finally $D_{p^s-1}/64^{p^s-1}$ is a unit by induction from $D_0=1$. Hence $J(t^p)$ has unbounded coefficients, proving uniqueness by subtraction.
\end{proof}
The factor $1/2$ matches the double residue of the three-loop banana at the triangular fibre \cite{bkv}. Identifying a syntomic class requires an additional comparison.

\subsection{A planar density from the same primitive}
The coefficient estimate of Corollary~\ref{primitiveD} also concerns an analytic function with a direct probabilistic interpretation. Let $U=|1+e^{i\theta_1}+e^{i\theta_2}+e^{i\theta_3}|^2$ for independent uniform angles, and denote its density on $[0,16]$ by $k_4$. This is the squared distance of a four-step planar walk after fixing one angle. The density and its moments have been studied in \cite{bswz}.

\begin{proposition}\label{jumpJ}
With the logarithm real on the positive real axis, the continuation of $J$ to $\C\setminus[4,\infty)$ satisfies
\[
 J(t)=-32\int_0^{16}\frac{\log(1-tu/64)}u\,k_4(u)\,du .
\]
For $T>4$ the upper boundary value has imaginary part
\[
 \Im J(T+i0)=32\pi\int_{64/T}^{16}k_4(u)\frac{du}{u}
 \sim\frac{2}{3\pi}(T-4)^{3/2}\quad(T\downarrow4).
\]
Thus $k_4(64/T)=T\,(d/dT)\Im J(T+i0)/(32\pi)$ at continuity points.
\end{proposition}
\begin{proof}
The multinomial expansion gives $\mathbb E U^n=\sum_{i_1+\cdots+i_4=n}\binom n{i_1,i_2,i_3,i_4}^{\!2}=D_n$, by grouping the first two indices. Expand the logarithm for $|t|<4$ and then use analytic continuation. The singularity at $u=0$ in the integrand is removable. Taking the imaginary part uses the argument $-\pi$ above the threshold for $u>64/T$. This limit is dominated away from $u=0$ and uniformly bounded after division by $u$ near zero.

The only maximum on the three-torus is at the origin. There
\[
 16-U=\theta^{\rm t}(4I-\mathbf1\mathbf1^{\rm t})\theta+O(|\theta|^4),
\]
where $\mathbf1$ is the column of three ones. The determinant of the quadratic form is $16$, so the normalized volume of $U>16-\delta$ is asymptotic to $\delta^{3/2}/(24\pi^2)$. Use $\delta=16-64/T\sim4(T-4)$ and $1/u\sim1/16$ on this region to obtain the stated constant.
\end{proof}
This is a cut of the compact period primitive. It differs from the physical production cut of the three-loop amplitude, whose threshold for four unit masses is $16$.

\section{Two four-dimensional return problems}
The two specializations below identify the arithmetic normalization. The varying-weight boundary limits for the second walk are treated separately in \cite{PG25}. The relation of the primitive in the preceding section to the four-particle cut is proved in \cite{PG26}.
There is also a statistical interpretation of the pair in Theorem~\ref{extra}. In this section $h_n$ and $e_n$ denote the individual summands of $H_s$ and $E_s$. Write $r=\sqrt2$, $b=3+2r$ and $R=b^{-2}$. A Green function here is the generating series of the probabilities of return to the origin. The hypergeometric example is the even-time body-centred cubic walk in four dimensions \cite{gutt}. The second walk couples two binary choices to a balance condition.

\begin{proposition}\label{walk}
Both $(h_n)$ and $(R^n e_n)$ are return probabilities of centred, aperiodic finite-range walks on $\Z^4$. Their large-time laws are
\[
 h_n\sim\frac{1}{\pi^2 n^2},\qquad R^n e_n\sim\frac{b}{4\pi^2 n^2}.
\]
For the two Green functions $G_H(x)=\sum h_n x^n$ and $G_E(x)=\sum e_n(Rx)^n$, the derivatives diverge at $1$ as $\log(1/(1-x))$ times the respective constants above.
\end{proposition}
\begin{proof}
For the first walk each of the four independent increments is a binomial variable with two fair trials minus one. Its return probability at time $n$ is $\binom{2n}n/4^n$ per coordinate, giving the formula by Stirling's approximation.

For the second use the Laurent polynomial
\[
 K(X,Y,Z,T)=
 \frac{(1+X(1+Y)^2)(1+X^{-1}(1+Z)^2)}{YZ}
 (3+r(T+T^{-1})).
\]
The constant term of $K^n$ is $A_n P_n(3)$. Indeed the $X$ powers match the two indices $k$, giving $\sum_k\binom nk^2\binom{2k}{n}^2=A_n$ by \cite[\S9.9]{be}. The last factor gives the central Delannoy number $P_n(3)$ by \eqref{Brec} after rescaling. Thus $e_n=4^{-n}\CT K^n$. The probability generating function
\[
 K(X,rY,rZ,T)/K(1,r,r,1)
\]
has nonnegative coefficients summing to one. The normalizing constant is $4b^2$, and the substitution preserves the constant term of every power. This proves the assertion for $R^n e_n$.

For clarity, take independent indicators $I_1,I_2$ with probability $u=b/(1+b)$ of success. Conditional on $I_j=1$, take $B_j$ binomial with two trials and success probability $s=r/(1+r)$, independently for the two copies. Put $B_j=0$ when $I_j=0$. The first three increments are $(I_1-I_2,B_1-1,B_2-1)$, and the fourth independently has masses $r/b,3/b,r/b$ at $-1,0,1$. We have $2us=1$. The support contains zero and generates $\Z^4$: with both indicators active it gives the last three coordinate directions, and changing just one indicator gives a unit in the first projection. With $q=1-u$ the covariance matrix is
\[
 \Sigma=\begin{pmatrix}
 2uq&q&-q&0\\q&s&0&0\\-q&0&s&0\\0&0&0&2r/b
 \end{pmatrix},\qquad
 \det\Sigma=(2r/b)\,2qs(us-q)=b^{-2}.
\]
The lattice local central limit theorem \cite{ll} now gives $(2\pi n)^{-2}/\sqrt{\det\Sigma}$ as the leading term. Comparing the differentiated series termwise with $\sum_{n\ge1}x^{n-1}/n$ gives the last assertion.
\end{proof}
This gives two different critical amplitudes with the same exponent. The arithmetic comparison uses $x=1$ in the first Green function and the \emph{finite} sums at $x=b^2$ in the second. The latter lies beyond the radius of convergence. Thus the determinant congruence concerns finite return sums with a weight, and does not identify two real critical values.

\section{The inhomogeneous equation and limits of the method}
For a row of Table~\ref{par} let $\theta=t\,d/dt$ and
\[
 \D=\theta^3-t(2\theta+1)(a\theta(\theta+1)+b)+ct^2(\theta+1)^3 .
\]
The inhomogeneous equation $\D U=t/\sqrt{\Delta(t)}$, $U(0)=0$, gives exactly the Legendre truncations. In fact subtract the coefficient equation for $G$ times $U_n$ from the one for $U$ times $A_n$. Writing $U_n=[t^n]U$, one gets
\[
 n^3(A_{n-1}U_n-A_nU_{n-1})
 =c(n-1)^3(A_{n-2}U_{n-1}-A_{n-1}U_{n-2})+A_{n-1}B_{n-1}
\]
with zero initial boundary term. Thus $H_s=N^3 c^{1-N}(A_{N-1}U_N-A_NU_{N-1})$. The chain rule gives $\D(\Theta v)=\partial^3v/M$ by \eqref{quadratic} and $\D G=0$. The modular source is therefore $M t/d=f_L$. For the central-binomial Domb product the source instead is $t/\sqrt{1+4t}$ and the modular form is $f_6(q)\sqrt{1+16t}=f_6(q)+8f_6(q^2)$, by squaring and the weight eight bound at level twelve. In this case the same boundary computation uses $[t^j](1+4t)^{-1/2}$.

This distinction explains why two truncations can have the same good-prime eigenvalues. Neither the eigenvalues nor the estimate identify a preferred motivic extension. The proof requires a stable pole divisor under Hecke, a rational coordinate with separated cusps and a primitive with the interpolation property. Elliptic points or interior poles in a different hypergeometric parametrization require a fresh argument. We make no assertion for all fourteen hypergeometric data.

\section{Code and reproducibility}
The manuscript, its LaTeX source and the accompanying computational material are archived together at Zenodo, DOI \href{https://doi.org/10.5281/zenodo.25935153}{10.5281/zenodo.25935153}. The archive README lists the scripts and gives the commands for reproducing the checks.

Run \texttt{python verify.py} with assertions enabled. It compares the eta identities through degree 48 and checks 335 hypergeometric cuts by separating powers of $p$ in the central binomial recurrence. In 285 of these the next digit is nonzero. For the Legendre rows run \texttt{python legendre.py} with the Windows CUDA driver and NVRTC 12. The kernel \texttt{busqueda.cu} computes the transform using
\[
 B_n=\sum_{2j\le n}\frac{n!}{(n-2j)!(j!)^2}
 a^{n-2j}\left(\frac{a^2-c}{4}\right)^j .
\]
This follows by extracting the constant term of $(a+x+(a^2-c)/(4x))^n$. The CPU computes $A_n$ by \eqref{Arec} and independently checks every product using the three-term recurrence for $B_n$. Across 290 batches on an NVIDIA GeForce RTX 3050 the two evaluations agree for 1,763,825 terms, counting repeats across batches. In \texttt{legendre.csv} the last column is the residual digit at exponent $4s-1$. It is nonzero in 1,512 of 1,675 cases. The largest cut has length 15,987.
\begin{center}
\begin{tabular}{lrrrrrr}
\toprule
Height &1&2&3&4&5&6\\
\midrule
Legendre cuts&805&600&170&70&25&5\\
Hypergeometric cuts&161&120&34&14&5&1\\
\bottomrule
\end{tabular}
\end{center}
The separate computation \texttt{python comparison.py} evaluates the determinant of Theorem~\ref{extra} from the integer recurrences for $A_n,B_n$ and the central binomial coefficient. It uses one common modulus for adjacent cuts, avoiding subtraction at mismatched precision. Among primes $5\le p\le3000$ and heights with $p^s\le16000$ all 468 determinants satisfy the bound. Counts for heights one to six are $428,28,7,3,1,1$, respectively. The least valuations observed are $5,8,11,14,18,21$. The last two heights sample only $p=5$.

The second CUDA calculation \texttt{paired.py} evaluates the two sums from binomial coefficients. It uses the formula for $A_n$ in Proposition~\ref{walk} and $P_n(3)=\sum_k\binom nk^2 2^k$. There were 848 prime-height pairs and 3,275,764 indices. For all 273 pairs whose modulus allowed one further digit, the latter was recorded, and it was nonzero in 264. The heights $1,\ldots,6$ comprised $781,49,11,4,2,1$ pairs, respectively.

For an independent check, \texttt{height\_two.py} starts the two recurrences at precisions $10+3(p-1)$ and $10+p-1$ and removes the exact loss at each multiple of $p$ in the denominator. It compares both cuts with the GPU data at every common prime. Among the 68 primes from $5$ through $349$ the second determinant is zero modulo $p^9$ precisely for $5,31,53,67,197$. Corollary~\ref{sharp} propagates the result at all five primes. The rational identities for the residue covector, derivative, and small-prime cases are checked by \texttt{projection.py}.

A nonzero residual digit is already a certificate of sharpness for an individual cut. These finite checks are independent of the proof. For case (ii) the separate Domb convolution is given in \texttt{domb/alturas\_cuda.py}, and \texttt{domb/identidades.py} verifies the resulting recurrence and modular expansions. The file \texttt{symmetry.py} checks the change of coordinate and the two-variable projection used in Theorem~\ref{extra}.

\subsection{A block certificate for the exceptional primes}
The files \texttt{blocks.py} and \texttt{blocks.cu} cover all $1,227$ primes $5\le p<10^4$, or $37,546,387,947$ summand indices at height two. Both $d_p$ and $u_p$ are nonzero throughout this range. In particular the unique trace $\tau_p$ of Theorem~\ref{contact} exists for each tested prime. The only nonordinary traces in the range occur at $11$ and $3137$. The full list of exceptional primes, with $r_s=\Delta_s/p^{3s+3}\bmod p$ for $s=2,3$, is
\[
\begin{array}{r|r|rr|r|rr}
p&A&d_p&u_p&1+Ac\bmod p&r_2&r_3\\
\hline
5&-2&3&4&4&3&3\\
31&-160&9&8&28&3&27\\
53&-242&43&35&42&9&43\\
67&188&15&63&21&43&48\\
197&1086&58&95&0&180&69\\
577&23234&73&318&0&540&497
\end{array}
\]
The last column uses \texttt{tower.py} and \texttt{tower.cu}. In particular $r_2$ need not be the limiting digit. Since the third height gives two stable digits by Theorem~\ref{contact}, for every prime in this table
\[
 v_p(\Delta_1)=5,\qquad
 v_p(\Delta_s)=3s+3\quad(s\ge2),\qquad
 \mathscr C_p\simeq\Z/p^3\Z .
\]
The finite computations plus the precision estimate prove these conclusions subject to the integer calculations. The next paragraphs specify how to reproduce them.

At the start of a block put $m=bp$. For $0\le j\le p$ set $f_j=\prod_{l=1}^j(m+l)$, $t_j=\prod_{l=1}^j(2m+2l-1)$, and
\[
 B_j=f_j^3 A_{m+j},\qquad C_j=f_j P_{m+j}(3).
\]
With $n=m+j$, for $j\ge1$ the recurrences become
\[
 B_{j+1}=(2n+1)(12n(n+1)+4)B_j-16 n^6 B_{j-1},
 \quad C_{j+1}=3(2n+1)C_j-n^2 C_{j-1}.
\]
At $j=0$ use the unscaled previous values with factors $-16m^3$ and $-m$. Propagate the two basis vectors in each recurrence. Starting with $S_0=B_0 C_0$ and $V_0=1$, update
\[
 S_j=4(m+j)^4 S_{j-1}+B_j C_j,\qquad
 V_j=16(m+j)^4 V_{j-1}+t_j^4 .
\]
The block contributions to $E$ and $H$ are respectively
\[
 \frac{4^{-m}S_{p-1}}{4^{p-1}f_{p-1}^4},\qquad
 \left(\frac{\binom{2m}m}{4^m}\right)^4
 \frac{V_{p-1}}{16^{p-1} f_{p-1}^4}.
\]

Only unit inverses occur inside the block. At its end the program tests divisibility by $p^3,p,p$ of the two first-row numerators for the $B,C$ transfers and of $t_p$, respectively. This certifies that the transfer on arbitrary input pairs is integral after division by these factors. For height two it uses seven base-$p^2$ digits, retaining eleven $p$-adic digits after division. For height three it uses ten base-$p^2$ digits and composes $p$ transfers before removing the additional powers of $p$ from $m+p$ at a multiple of $p^2$. It again tests both columns of the composite transfer before division. The resulting precision is at least fourteen digits. No transfer past the last summand is needed. Unsigned convolutions including carry are bounded by $8\cdot10^{16}$ at height two and $2\cdot10^{12}$ at height three for the stated input ranges. The script \texttt{contact.py} checks the reductions, compares the six cases at height two with higher-precision scalar recurrences and checks the table against the height-three output.

\subsection{Recovering a displaced trace}
The second stable digit also determines where the congruence would have lifted. Put $g_j=\delta_j(D)/p^{3j+2}$ for $j\ge1$. The divided difference gives the useful precision-three formula
\[
 \mathcal B_p(T)\equiv g_1+g_2T+g_3T^2+g_4T^3\pmod{p^3}.
\]
Indeed every pair involving two positive powers of $x,y$ contains $xy=p^3$, and the constant term of $G$ is zero. In the remaining terms $S_l(T)\equiv T^l\bmod p^3$ and $v_p(g_j)\ge j-2$. In particular, at exceptional primes with $u_p\ne0$ one obtains
\[
 \tau_p\equiv A-p\,r_3/u_p\pmod {p^2},\qquad
 r_3-r_2\equiv A^2\delta_3(D)/p^{12}\pmod p.
\]
The first formula uses the unit derivative. For the second apply \eqref{propagate} at $s=3$ and use $E_2\equiv A^2\bmod p$. The reduced residues are
\[
\begin{array}{r|rrrrrr}
p&5&31&53&67&197&577\\
\hline
A\bmod p^2&23&801&2567&188&1086&23234\\
\tau_p\bmod p^2&13&336&977&992&16058&222299\\
\delta_3(D)/p^{12}\bmod p&0&27&19&48&195&322
\end{array}
\]
Agreement at the second height alone would give an incorrect lifted trace in five of the six cases. These computations use the actual trace in the coefficients $g_j$ throughout.

\subsection{An independent count on the Fermi threefold}
For every odd prime let $N(p)$ count the solutions of the Fermi equation in $(\F_p^\times)^4$. Theorem 1 of \cite{ao} gives
\[
 A=p^3-2p^2-7-N(p),\qquad
 \mathcal E_p=d_p-(7+N(p))u_p\quad\text{in }\F_p
\]
for the second identity when $p\ge5$. Thus for $u_p\ne0$ the precise point-count condition is $N(p)\equiv d_p/u_p-7$. The count is independent of the Hecke error computation, but the target still varies with $p$.

The additional run \texttt{extend.py} rechecks the shared prime $9973$ before recording $318$ further primes less than $13000$ in \texttt{extension.csv}. It uses the same seven-digit CUDA recurrence. Products with carry are bounded by $8p^4$ for the convolutions and $7p^4$ for the linear scalings, well within unsigned $64$-bit arithmetic. The combined calculation comprises $1545$ primes and $79\,932\,909\,081$ indices at height two. No further exceptional primes occur. Both $d_p$ and $u_p$ are nonzero throughout. The two nonordinary primes remain $11$ and $3137$.

For a separate check, let $h(a)$ count the $x\in\F_p^\times$ with $x+x^{-1}=a$. Then $b=h*h$ under addition on $\F_p$ gives $N(p)=\sum_a b(a)b(-a)$. The program \texttt{fermi.py} packs $h$ in base $2^{16}$, squares the packed integer and folds at degree $p$. Each ordinary convolution coefficient is at most $4p<2^{16}$, so there is no carry. It checks all $1545$ traces, both expressions for $\mathcal E_p$, and the Gram determinant in Corollary~\ref{intersection} at height two. The Gram identity is a check in the quadratic algebra. It does not compute intersections by resolving the threefold. The script \texttt{jets\_check.py} verifies the interpolation and harmonic correction at primes up to $23$. The residue algorithm itself is not used to generate the table.

\section{Open questions}
\begin{enumerate}
\item Do infinitely many primes satisfy $\mathcal E_p=0$? The residue formula reduces the input length. The moving target in the point count is the remaining difficulty. Even nonvanishing of $u_p$ for all $p$ is open.
\item Can a pair of relative classes over a fixed base recover $Z_H,Z_E$ by a local regulator without inserting the truncated sums? Proposition~\ref{globalob} excludes two independent fixed pure self-correspondences.
\item Can one identify an integral lattice directly on a single model at every good prime, including the primes excluded by the spreading argument? Does the residue identity extend to other pairs with a common weight-four form?
\end{enumerate}

\end{document}